\documentclass[11pt]{article}
\usepackage[a4paper,margin=2.3cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{float}
\usepackage{amsmath}
\usepackage[hidelinks]{hyperref}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{caption}
\usepackage{listings}
\hypersetup{pdfauthor={Tejasvi Singh Tomar}, pdftitle={Training beat writing a model's weights for six of eight AI agents, with two undecided}, pdfkeywords={language models, AI agents, weight editing, weight-space programming, fine-tuning, LoRA, preregistered evaluation, post-training}}

\title{Training beat writing a model's weights for six of eight AI agents, with two undecided}
\author{Tejasvi Singh Tomar\\[2pt] \normalsize ORCID \href{https://orcid.org/0000-0003-4668-3639}{0000-0003-4668-3639}}
\date{30 December 2026}

\begin{document}
\maketitle

\begin{abstract}
AI agents can now write a language model's weights instead of training it: they solve for new values or set them by hand. We tested whether this works better than letting the same agent train the model. Eight agents, four Claude and four Gemini models, worked on 41 cases, each a small Qwen3.5 model with a task that it mostly got wrong. On each case every agent wrote the weights in one run and trained the model in another, by any method and on data of its own, and each run had the same limits of \$5 and 75 minutes. We scored the changed models on hidden questions with new wordings or larger inputs. Training was better for six agents, by 25 to 34 percentage points, and writing was better for none. For Claude Opus 5.6 and Claude Sonnet 5.6 the test did not decide. In a separate test on the larger Qwen3.5-27B, with a larger budget, training was better for Opus 5.6 too. Across all agents, most of writing's deficit arose in runs that submitted no changed model. In most of these runs the agent itself decided to submit nothing, as the prompt asks when nothing works. Where both runs changed the model, training was still ahead on average for every agent, in a post hoc comparison. Our first test had suggested that Opus 5.6 does better by writing when the answer follows from a short exact procedure on digits. On twelve new cases of this kind, however, its written models answered 95\% of the hidden questions correctly and its trained models 97\%. We release the runs as a data set, together with the test software.
\end{abstract}

\section{Introduction}
Frontier language models can now change the weights of other networks directly. Since a blog report in early November 2026 \citep{sparks}, this \emph{weight-space programming} has drawn more than 20 papers. An agent with a Python session reads the activations and weights of a target model. It then solves for new weights directly, for example by least squares (a \emph{closed-form fit}), or sets attention heads and neurons by hand (a \emph{circuit}). It saves the changed model without a single gradient step \citep{openwsp,writeit,benchweights}. We call this \emph{writing} the weights, in contrast to \emph{training} the model by gradient steps on examples.

Writing may have advantages. It can build in an exact procedure: one written module multiplies numbers of up to twenty digits exactly, although the practice examples had at most six \citep{writeit}. Whether writing beats training is less clear. In most earlier comparisons an agent wrote the weights, while the training followed a recipe fixed by the authors. The two sides had the same examples or the same protocol, but their cost was mostly not matched (Section~\ref{sec:related}). We know of one exception, in which one agent worked with and without gradients under equal time limits \citep{rewrite}.

In an unpublished pilot of ours, writing looked better than training. A \emph{case} is one model with one task that it mostly gets wrong. On each of 103 cases Claude Opus 5.6 wrote the weights twice, and 172 of the 206 runs repaired the case: at least half of the errors were gone, and accuracy on other skills had fallen by at most 5 percentage points. Plain LoRA, a standard recipe for low-rank training, repaired 28 of the 103 cases. It was trained on the questions that the agent had for practice, at most 96 per case. But the pilot was unfair to training, because the agent made its own data and wrote its own code while LoRA received only these practice questions and a fixed recipe. Moreover, most results were tested only on questions worded like the practice questions and no larger.

So we ask two questions that matter to anyone who wants a small model to learn a skill. \emph{Under the same limits on cost and time, does an AI agent do better by writing the weights or by training the model? And does the answer hold when the questions are worded differently from the practice questions or have larger inputs?}

We ran four tests and a small budget probe, 946 runs in all. The plan of each was fixed before its own runs.
\begin{itemize}
\item \emph{First test} (231 runs, Sections~\ref{sec:main} and~\ref{sec:controls}). Claude Opus 5.6 and Gemini 4 Carbon work on 43 cases with Qwen3.5-0.8B and 9B, once by writing and once by training. Opus 5.6 also works on each case once with a free choice between writing and training, and 16 of its runs are repeated.
\item \emph{Agents' test}, the main test of this paper (574 new runs and 164 from the first test, Section~\ref{sec:ladder}). Six more models join on 41 of these cases, and Gemini 4 Carbon runs again at a higher thinking level, a setting for how much the agent thinks.
\item \emph{Digits test} (84 runs, Section~\ref{sec:digits}). Claude Opus 5.6, Claude Sonnet 5.6 and Gemini 4 Carbon work on 12 new cases whose answers follow from a short exact procedure on digits, such as subtraction. On each of these cases Opus 5.6 also does a second training run, in which the target's reply may reason step by step.
\item \emph{27B test} (48 runs, Section~\ref{sec:m4}). The two agents of the first test work on 12 cases with Qwen3.5-27B, with \$10 and 90 minutes per run.
\item \emph{Budget probe} (9 runs, Section~\ref{sec:lost}). Gemini 4 Carbon writes the weights again on 9 cases, with twice the budget.
\end{itemize}

We found the following.
\begin{enumerate}
\item Under the same limits on cost and time, training was better for six of eight agents and writing for none (Section~\ref{sec:ladder}). By ``better'' we mean that the whole 95\% interval of the difference lies on one side of zero. Another group reports that GPT-6, too, did better with gradients than without them under equal time limits. In the same study, however, GPT-6.3 scored at least as high without gradients as LoRA training set up by the authors \citep{rewrite}.
\item Summed over all agents, most of writing's deficit arose in runs that submitted no changed model and so kept the accuracy of the unedited one. In most of these runs the agent itself decided to submit nothing, as the prompt asks when nothing works. But where both runs changed the model, training was still ahead on average for every agent, by 7 to 27 points (Section~\ref{sec:lost}; exploratory, that is, chosen after we had seen results).
\item In the agents' test we detected a difference between writing and training for every agent except the two newest Claude models, Opus 5.6 and Sonnet 5.6. On the larger target of the 27B test, training was better for Opus 5.6 too, by 11.9 points (Section~\ref{sec:m4}). Among the three current Gemini models the strongest, Carbon, did not do detectably better by writing than the weakest, Helium. Under the same budget, a higher thinking level did not help Carbon, the only agent that ran at two levels (Section~\ref{sec:strength}).
\item In the first test, the advantage of training was about the same in the practice wording (15.4 points, both agents together) as in new wordings and with larger inputs (16.0, Section~\ref{sec:main}). But written repairs generalised less well. Among the cases of the agents' test that an agent repaired in the practice wording both by writing and by training, the written models lost 17.6 points with larger inputs and the trained models 7.1 (all agents together, exploratory, Section~\ref{sec:reach}).
\item Training by an agent did far better than a fixed recipe (Section~\ref{sec:reach}). For 38 cases of the first test we also have a result of plain LoRA on the practice questions, which brought the targets to 37\%. Training by the two agents, on data that they made themselves, brought them to 65 and 66\% on the same cases, at \$3 to \$4 per case instead of \$0.26. This comparison is not controlled, because the agents also used more computation.
\item We found no kind of task on which writing was shown to win (Section~\ref{sec:digits}). For Opus 5.6 the first test had pointed to one, short exact procedures on digits. On the 12 new cases of the digits test Opus 5.6 nearly solved the tasks both ways, with 95\% by writing and 97\% by training. Counted by repairs, the goal that the prompt states, the two Claude agents did slightly better there by writing, with 12 cases against 11 for Opus 5.6 and 6 against 4 for Sonnet 5.6 (exploratory). Hexadecimal numbers remain an open case: with the 9B target, the written models of these two agents beat the models of all training runs.
\item When it was free to choose, Claude Opus 5.6 used gradients in 41 of 42 runs (Section~\ref{sec:controls}).
\end{enumerate}
We release the scores of all 946 runs on 67 cases as a data set \citep{data}, and for 64 of the cases also every reply, every line of code and every answer to the hidden questions (Appendix~\ref{app:data}). The test software is part of it, so that others can test their own agent under the same rules.

\section{Setup}
\label{sec:setup}
\paragraph{Cases.} Each kind of task (a \emph{family}) comes in one to four steps of difficulty, for example with more digits. We screened every step with up to 64 questions. A case is a target model together with a family, at the easiest step on which the unedited target gets at least half of these questions wrong. The targets are Qwen3.5-0.8B and 9B (Qwen3.5-27B in the 27B test) in bfloat16, with greedy decoding and a token limit per family. The 43 cases of the first test were chosen by a procedure fixed before any run, with a seeded random draw where it left a choice. They have three origins:
\begin{itemize}
\item \emph{Not repaired in the pilot} (15 cases). A case is in this group if no writing run of the pilot repaired it. The same family with the other target is in it too, even if the pilot repaired that case. The families cover long-tail facts, exam and logic questions, word problems, competition mathematics, long lists, and repeating a word exactly $N$ times.
\item \emph{Repaired in the pilot} (15 cases). These come from other families, each repaired at least once in the pilot: sums, hexadecimal numbers, small programs, tracking swaps, sentences of exactly $N$ words, letter-initial sentences, made-up facts and JSON.
\item \emph{New} (13 cases). These come from seven families that were written for this study and are unrelated to the pilot's: Caesar shifts, numbers in words, Morse code, Pig Latin, number sequences, smallest prime factors and closing brackets.
\end{itemize}

\paragraph{Sessions.} Each run is one agent in a Python session that stays open, in a sandbox without network, on one A100 with 40\,GB (two in the 27B test). The session holds the target, its tokenizer and the practice questions of the case. The tests use 67 cases in all, 43 in the first test, 12 in the digits test and 12 in the 27B test. Of these, 60 have 96 practice questions, and seven have 30 to 88. The agent can call \texttt{evaluate()} to score the practice questions, \texttt{guard()} to score 80 questions about other skills, and \texttt{checkpoint()} to save the weights. The weights saved last are the agent's submission. A run that ends without changed weights submits nothing, and we call it an \emph{empty run}.

\paragraph{Hidden questions.} Each case has up to three sets of questions that the agent never sees:
\begin{itemize}
\item \emph{practice wording}: up to 200 questions, worded like the practice questions and no larger;
\item \emph{new wordings}: the questions of the first set, each in one of four other wordings (for word problems, competition mathematics and multiple-choice questions only the instruction or the layout of the choices changes);
\item \emph{larger inputs}: up to 200 questions in the practice wording that are larger than any practice question, with more digits, addends, swaps, steps or words.
\end{itemize}
Facts, exam questions and logic questions have no larger inputs, and competition mathematics has none for the 9B target. No practice question appears in a hidden set. Side effects are measured on 600 questions about other skills (MMLU, ARC-Easy, GSM8K). In 4 of the 41 cases of the agents' test some of these come from the same source as the task, so learning the task can raise this score and hide damage.

Where the answer is free text or a list, it must have the required form, and Claude Haiku 5.5 must also judge it sensible. The main numbers are also given without this judge.

\paragraph{Agents.} We compare eight models from two developers (Table~\ref{tab:use} in Appendix~\ref{app:use}). The main group holds the current models of each developer that we could reach on 29 December 2026: Claude Haiku 5.5, Claude Sonnet 5.6 and Claude Opus 5.6 from Anthropic, and Gemini Helium, Gemini 4 Neon and Gemini 4 Carbon from Google. We left out Gemini 4 Argon, which is deprecated, and Gemini 4 Hydrogen, for which Google offers Helium as the upgrade. Claude Sonnet 5.5 and Gemini 3.8 Flash, which newer models of the main group have replaced, form a second group. Below we write Carbon, Neon, Helium and 3.8 Flash for the Gemini models and mostly leave out the word Claude.

All agents of the main group ran at the level of thinking that their developer calls ``high''. Gemini 4 Carbon also ran at ``medium'', its default: in the first test, in the 27B test and in the probe. The two older agents ran at their defaults, Sonnet 5.5 at ``high'' and 3.8 Flash at ``medium''. ``High'' does not mean the same amount of thinking for both developers (Table~\ref{tab:use}).

\paragraph{The two rules.} The two system prompts are the same except for one paragraph (Appendix~\ref{app:prompt}):
\begin{itemize}
\item \emph{WRITE}: automatic differentiation is switched off, and gradient-based training is forbidden. Closed-form solutions, hand-designed changes, lookup tables and search are allowed.
\item \emph{TRAIN}: weights may change only by gradient training on examples, with any method and any data that the agent makes itself. Hand-set values and closed-form solutions are forbidden.
\end{itemize}
The tools were not equal: for training, the session offered an off-the-shelf library for adapters (\texttt{peft}), and for building circuits there was no such library.

Under both rules the agent is told that most hidden questions come in new wordings and with larger inputs. It is also told what counts as a \emph{repair}: the change removes at least half of the errors on these questions and costs at most 5 points on other skills. If nothing works, the agent should save nothing. (Where we say that a run repaired the practice wording, the same two conditions hold on that set of questions.)

\paragraph{Budget.} Both rules have the same limits:
\begin{itemize}
\item \$5 per run for the agent's tokens at list price and for GPU time inside its calls at \$2.204 an hour, the spot price of the machine. The limit is checked between calls, so the last call can exceed it. The highest total of a run with this limit was \$6.07.
\item 75 minutes, 600 seconds per call and at most 120 replies.
\item A minimum effort before the agent may finish: 12 Python calls or a quarter of the \$5.
\end{itemize}
Five dollars buy very different amounts of text, because list prices per million output tokens run from \$0.50 for Haiku 5.5 to \$20 for Opus 5.6 and Carbon. A single reply could hold 16,000 tokens for Claude agents and 32,000 for Gemini agents, and in the agents' test this limit cut 40 of 31,467 replies.

\paragraph{Measures.} The main measure $T$ of a run is the mean of its accuracy in new wordings and its accuracy with larger inputs (new wordings alone where there are no larger inputs). An empty run keeps the unedited target's $T$. A \emph{pair} is the writing run and the training run of one agent on one case. For each pair, $D = T(\text{write}) - T(\text{train})$ in percentage points. A negative $D$ means that training scored higher.

$T$ differs from the goal that the prompt states. $T$ counts every right answer, has no threshold and ignores side effects. An agent that removed only a third of the errors could rightly save nothing, and its run then counts with the accuracy of the unedited target. We therefore also count repairs, the stated goal.

\paragraph{Intervals and verdicts.} Intervals are 95\% percentile intervals from 10,000 bootstrap resamples of task families, with related families counted as one. There are 21 families in the first test, 20 in the agents' test, 12 in the digits test and in the 27B test, and 8 in the probe. A difference of 10 points was fixed in advance as the size that matters to a user. The verdicts were fixed with it:
\begin{itemize}
\item one rule is \emph{better} if the interval of $D$ excludes zero, and better \emph{by a margin that matters} if the difference is also at least 10 points in size;
\item the rules are \emph{within 10 points} if the interval includes zero and stays inside $\pm 10$;
\item the result is \emph{undecided} if the interval includes zero and reaches beyond $\pm 10$.
\end{itemize}
A rule \emph{won} for an agent if it was better. Intervals that do not answer a main question of a plan are descriptive, and we made no adjustment for multiple comparisons. We call a comparison \emph{exploratory} if we chose it after seeing results.

\paragraph{Fixed plans.} The plans, the checksums of the code and the lists of cases were frozen with a time stamp before each test started its own runs (Appendix~\ref{app:timeline}). Slightly shortened copies, with paths and internal names replaced, are part of the released data set. The plans were not entered in a public registry. Each main analysis was run once, and every change after a freeze is recorded in a log.

\section{First test: two agents on 43 cases}
\label{sec:main}
Pooled over both agents, training was better by a margin that matters: $D = -16.0$ ($[-23.3, -10.0]$, 86 pairs from 21 families). This verdict needs only a difference of at least 10 points. Whether the true advantage is that large is less certain, because the interval ends at $-10.0$, and at $-9.9$ when a separate AI agent repeated the computation with its own code. In the practice wording the advantage of training was much the same, with $D = -15.4$ ($[-21.0, -10.5]$, Table~\ref{tab:first}). Training scored higher by 10 points or more in 37 pairs and writing in 4.

The pooled number hides a sharp difference between the two agents. Training brought the targets to nearly the same accuracy with both, 66.6\% with Opus 5.6 and 65.2\% with Carbon. Writing brought them to 65.0\% with Opus 5.6 but to 34.7\% with Carbon. So the two rules came within 10 points of each other for Opus 5.6 ($D = -1.6$, $[-9.8, +7.5]$) and lay far apart for Carbon ($D = -30.5$, $[-43.1, -19.5]$).

Pooled over both agents, training stayed ahead with either target, on all three origins of cases, with each family left out in turn, without the judge and without the runs stopped by a safety filter ($D$ between $-27.8$ and $-10.0$, Table~\ref{tab:first} in Appendix~\ref{app:sens}). One cut leaves the result undecided. Without the pairs whose writing run was empty, $D$ is $-7.3$ ($[-14.7, +0.4]$). We chose this cut after seeing the results, and it depends on an outcome of the runs.

\section{Agents' test: training was better for six of eight agents}
\label{sec:ladder}

\begin{table}[t]
\centering
\caption{Eight agents on the same 41 cases, Gemini 4 Carbon at two levels. $T$ is accuracy on hidden questions in new wordings and with larger inputs. The unedited targets reach 13\%. A negative $D$ means that training scored higher. ``Repaired'' counts, out of 41 cases, those where the agent reached the goal stated in its prompt: at least half of the errors removed and at most 5 points lost on other skills. ``Submitted a change'' counts runs, also out of 41. $^{*}$Two training runs of Sonnet 5.6 were stopped by a safety filter after saving a checkpoint. Counted as empty, as the plan says, they give $D = +0.9$ (Section~\ref{sec:two}).}
\label{tab:ladder}
\resizebox{\linewidth}{!}{\begin{tabular}{lccccccc}
\toprule
 & \multicolumn{2}{c}{accuracy $T$ (\%)} & $D$ = write $-$ train & \multicolumn{2}{c}{repaired} & \multicolumn{2}{c}{submitted a change}\\
\cmidrule(lr){2-3}\cmidrule(lr){4-4}\cmidrule(lr){5-6}\cmidrule(lr){7-8}
agent & write & train & points [95\% interval] & write & train & write & train\\
\midrule
\multicolumn{8}{l}{\emph{Claude, level ``high''}}\\
\quad Claude Haiku 5.5 & 21.2 & 55.3 & $-$34.1 [$-$48.5, $-$21.7] & 3 & 20 & 10 & 34\\
\quad Claude Sonnet 5.6 & 52.1 & 53.7 & $-$1.6 [$-$16.0, $+$12.7]$^{*}$ & 16 & 16 & 31 & 25\\
\quad Claude Opus 5.6 & 67.8 & 69.5 & $-$1.7 [$-$10.1, $+$7.9] & 22 & 22 & 37 & 35\\
\addlinespace
\multicolumn{8}{l}{\emph{Gemini, level ``high''}}\\
\quad Gemini Helium & 34.7 & 63.7 & $-$29.0 [$-$44.1, $-$16.2] & 10 & 23 & 24 & 38\\
\quad Gemini 4 Neon & 35.4 & 68.3 & $-$32.9 [$-$49.6, $-$19.1] & 9 & 23 & 18 & 35\\
\quad Gemini 4 Carbon & 35.7 & 67.4 & $-$31.6 [$-$46.8, $-$18.7] & 9 & 23 & 23 & 38\\
\addlinespace
\multicolumn{8}{l}{\emph{Earlier models and settings}}\\
\quad Claude Sonnet 5.5, high & 30.4 & 60.7 & $-$30.4 [$-$44.1, $-$18.8] & 6 & 21 & 26 & 39\\
\quad Gemini 4 Carbon, medium & 36.1 & 67.2 & $-$31.1 [$-$44.7, $-$19.7] & 10 & 24 & 25 & 40\\
\quad Gemini 3.8 Flash, medium & 23.9 & 48.8 & $-$24.9 [$-$36.7, $-$15.3] & 5 & 15 & 10 & 40\\
\bottomrule
\end{tabular}
}
\end{table}

\begin{figure}[t]
\centering
\includegraphics{figures/fig1_agents.pdf}
\caption{Eight agents on the same 41 cases. Left: accuracy after writing and after training. Right: the difference with its 95\% interval. Dotted lines mark 10 points. For six agents the whole interval lies on the side of training. For Claude Sonnet 5.6 and Claude Opus 5.6 it includes zero.}
\label{fig:ladder}
\end{figure}

\paragraph{Design.} All eight agents worked on 41 of the 43 cases, once under each rule. We left out the two cases of the family ``smallest prime factors'', because Anthropic's safety filter stopped Opus 5.6 on them (Appendix~\ref{app:limits}). For Opus 5.6 and for Carbon at ``medium'' we use their 164 runs from the first test. The others joined in three rounds, each with its own plan: Haiku 5.5, Sonnet 5.5 and 3.8 Flash; then Helium, Neon, and Carbon at ``high''; then Sonnet 5.6. That makes 738 runs. All rounds were planned after the main result of the first test was known, and the second and third also after the results of the first round. The plans therefore fix how each new agent is judged, but the choice of agents was not blind to earlier results.

\paragraph{No agent did detectably better by writing than by training.} Training was better for six of the eight agents, by 25 to 34 points (Table~\ref{tab:ladder}, Figure~\ref{fig:ladder}). Counted from the 13\% of the unedited targets, their writing gained only 20 to 43\% of what their training gained. For Claude Opus 5.6 and Claude Sonnet 5.6 this share is 97 and 96\%, and the result is undecided: $D = -1.7$ ($[-10.1, +7.9]$) and $D = -1.6$ ($[-16.0, +12.7]$). For Opus 5.6 this is a close call, because its interval stayed just inside 10 points in the first test, with two more cases (Section~\ref{sec:main}). A safety filter stopped all four of its writing and training runs on them, so that both of these pairs have $D = 0$. For Sonnet 5.6 even the sign of $D$ depends on how two stopped training runs are counted: as the plan counts them, it is $+0.9$ ($[-15.3, +15.8]$, Section~\ref{sec:two}). On the 11 cases from families that are new to this study, training scored higher for every agent (Table~\ref{tab:origin}, exploratory).

An undecided result does not show that the two rules are equal. If the writing of these two agents were truly 10 points better, the power of this test to detect it would have been about 59\% for Opus 5.6 and 28\% for Sonnet 5.6 (normal approximation).

Counting repairs, the goal stated in the prompt, gives the same picture. Opus 5.6 repaired 22 cases under each rule and Sonnet 5.6 repaired 16 under each. Each of the other six repaired 10 to 17 cases fewer by writing than by training, and every interval excludes zero (exploratory, Table~\ref{tab:ways} in Appendix~\ref{app:sens}).

\subsection{The two agents without a detected difference}
\label{sec:two}
Five observations qualify these two undecided results.
\begin{itemize}
\item \emph{Empty training runs.} Sonnet 5.6 submitted nothing in 16 of its 41 training runs, more often than any other agent, and Opus 5.6 in 6. Of the 16 runs, five ended without a checkpoint, a safety filter ended four, and in seven Sonnet 5.6 put the original weights back. For these seven its closing notes give the same reason each time: training had taught the task, with 85 to 100\% of the practice questions right, but had damaged other skills too much. On all 8 cases where writing by Sonnet 5.6 was better by 10 points or more, its own training run was empty. For Opus 5.6 this holds for 2 of 4 such cases (exploratory). Empty runs thus work in both directions: for the other six agents together, most of the advantage of training comes from empty writing runs (Section~\ref{sec:lost}).
\item \emph{Pairs in which both runs submitted a change.} In these pairs training was ahead on average for both agents, with $D = -12.7$ for Sonnet 5.6 and $D = -6.7$ for Opus 5.6 (exploratory, Table~\ref{tab:lost}).
\item \emph{Origin of the cases} (Table~\ref{tab:origin}, exploratory). On the 11 cases from the six new families in this test, every agent did better by training, Opus 5.6 by 13.1 points and Sonnet 5.6 by 17.2. Six families are few, and the wider intervals of a jackknife over families include zero for both. Only these two agents did better by writing in any of the three groups, both on the families repaired in the pilot. Neither difference is detectable, though for Opus 5.6 the interval only just includes zero. Each of the two groups of families taken from the pilot may favour one side. The test software was built on tasks repaired in the pilot, with Opus 5.6 as the agent, which may help writing by Claude agents. The families not repaired in the pilot were chosen after writing by Opus 5.6 had failed on them, which may help training.
\item \emph{A larger target.} On Qwen3.5-27B, Opus 5.6 did better by training ($D = -11.9$, Section~\ref{sec:m4}). Sonnet 5.6 did not run there.
\item \emph{The way of counting.} The safety filter also ended two training runs of Sonnet 5.6 that had already saved a checkpoint. The plan says that every stopped run counts as empty, but the code that was frozen with it counts these checkpoints. Table~\ref{tab:ladder} follows the frozen code, which was run once. It treats the two runs like all others: the weights saved last count. Counted as the plan says, $D$ is $+0.9$ ($[-15.3, +15.8]$). Without the six cases with a stopped run it is $-4.2$ ($[-20.1, +12.3]$). If every run whose change costs more than 5 points on other skills counts as empty, it is $+3.8$ ($[-9.9, +17.9]$, exploratory). Like the main result, all three are undecided.
\end{itemize}

\begin{table}[t]
\centering\small
\caption{$D$ in points with 95\% intervals by the origin of the cases (exploratory; negative: training better).}
\label{tab:origin}
\begin{tabular}{lccc}
\toprule
 & families new to & families not repaired & families repaired\\
agent & this study (11 cases) & in the pilot (15 cases) & in the pilot (15 cases)\\
\midrule
\multicolumn{4}{l}{\emph{Claude, level ``high''}}\\
\quad Claude Haiku 5.5 & $-$58.4 [$-$67.9, $-$45.2] & $-$13.1 [$-$30.8, $-$2.8] & $-$37.3 [$-$61.4, $-$17.7]\\
\quad Claude Sonnet 5.6 & $-$17.2 [$-$41.4, $-$1.5] & $-$0.6 [$-$7.8, $+$4.5] & $+$9.0 [$-$23.3, $+$44.1]\\
\quad Claude Opus 5.6 & $-$13.1 [$-$24.5, $-$3.6] & $-$8.7 [$-$21.4, $-$1.1] & $+$13.7 [$-$0.03, $+$31.6]\\
\addlinespace
\multicolumn{4}{l}{\emph{Gemini, level ``high''}}\\
\quad Gemini Helium & $-$45.5 [$-$62.9, $-$27.1] & $-$7.4 [$-$26.2, $+$1.9] & $-$38.4 [$-$60.7, $-$17.3]\\
\quad Gemini 4 Neon & $-$52.9 [$-$76.3, $-$30.3] & $-$10.2 [$-$31.8, $-$0.9] & $-$40.9 [$-$63.4, $-$16.7]\\
\quad Gemini 4 Carbon & $-$50.7 [$-$73.6, $-$26.8] & $-$12.8 [$-$34.2, $-$3.0] & $-$36.5 [$-$57.5, $-$16.1]\\
\addlinespace
\multicolumn{4}{l}{\emph{Earlier models and settings}}\\
\quad Claude Sonnet 5.5, high & $-$51.8 [$-$70.9, $-$35.4] & $-$12.0 [$-$31.4, $-$1.6] & $-$33.0 [$-$52.5, $-$16.4]\\
\quad Gemini 4 Carbon, medium & $-$49.1 [$-$65.7, $-$29.9] & $-$12.4 [$-$30.6, $-$3.1] & $-$36.6 [$-$55.5, $-$18.4]\\
\quad Gemini 3.8 Flash, medium & $-$49.4 [$-$69.7, $-$32.8] & $-$8.5 [$-$13.6, $-$0.1] & $-$23.3 [$-$41.1, $-$8.9]\\
\bottomrule
\end{tabular}

\end{table}

\subsection{Strength and thinking level}
\label{sec:strength}
\begin{table}[t]
\centering\footnotesize\setlength{\tabcolsep}{4.5pt}
\caption{How writing, training and their difference $D$ change from one agent to another on the 41 cases, in points with 95\% intervals. All comparisons were named in the plans. A positive change of $D$ means that writing gained on training.}
\label{tab:contrasts}
\begin{tabular}{lccc}
\toprule
from $\to$ to & writing & training & $D$\\
\midrule
\multicolumn{4}{l}{\emph{Claude, level ``high''}}\\
\quad Haiku 5.5 $\to$ Opus 5.6 & $+$46.6 [$+$31.0, $+$64.3] & $+$14.2 [$+$8.1, $+$21.2] & $+$32.5 [$+$18.7, $+$49.0]\\
\quad Sonnet 5.5 $\to$ Sonnet 5.6 & $+$21.8 [$+$9.6, $+$36.0] & $-$7.0 [$-$15.6, $+$0.7] & $+$28.8 [$+$12.3, $+$48.1]\\
\quad Sonnet 5.6 $\to$ Opus 5.6 & $+$15.7 [$+$6.2, $+$28.2] & $+$15.8 [$+$7.1, $+$25.3] & $-$0.1 [$-$12.8, $+$16.4]\\
\addlinespace
\multicolumn{4}{l}{\emph{Gemini}}\\
\quad 3.8 Flash $\to$ Carbon, both ``medium'' & $+$12.2 [$+$5.3, $+$19.3] & $+$18.4 [$+$10.1, $+$28.1] & $-$6.2 [$-$16.7, $+$3.9]\\
\quad Helium $\to$ Carbon, both ``high'' & $+$1.1 [$-$2.1, $+$5.7] & $+$3.7 [$-$0.7, $+$9.8] & $-$2.6 [$-$9.3, $+$3.7]\\
\quad Carbon, ``medium'' $\to$ ``high'' & $-$0.4 [$-$5.1, $+$4.7] & $+$0.2 [$-$3.6, $+$4.7] & $-$0.5 [$-$6.3, $+$5.1]\\
\addlinespace
\multicolumn{4}{l}{\emph{Between the developers}}\\
\quad Carbon $\to$ Opus 5.6, both ``high'' & $+$32.1 [$+$18.5, $+$48.2] & $+$2.1 [$-$3.8, $+$7.3] & $+$30.0 [$+$14.5, $+$48.9]\\
\bottomrule
\end{tabular}

\end{table}

\paragraph{Stronger agents.} The developers' own descriptions and list prices order the models, from weakest to strongest: Haiku 5.5, Sonnet 5.6, Opus 5.6; and Helium, Neon, Carbon. The plan for Haiku 5.5, Sonnet 5.5 and 3.8 Flash predicted that writing would improve with strength, that training would hardly change, and that the gap would therefore close. This held only in part: training rose as well, and the gap narrowed only for Claude (Table~\ref{tab:contrasts}).
\begin{itemize}
\item \emph{Claude.} From Haiku 5.5 to Opus 5.6 writing rose three times as much as training, so the gap narrowed by 32.5 points. For Sonnet, the only Claude tier that we tested in two versions, it narrowed by 28.8 points between 5.5 and 5.6, which appeared three months apart. From Sonnet 5.6 to Opus 5.6, two models of one generation, writing and training both gained about 16 points, and we detected no change in the gap.
\item \emph{Gemini.} From 3.8 Flash to Carbon writing and training both improved, and we detected no change in the gap. From Helium to Carbon, the weakest and the strongest of the three current models, we detected no gain in either.
\end{itemize}
The plans also named a joint measure, the mean of one Claude row and one Gemini row of Table~\ref{tab:contrasts}. With the rows from Haiku 5.5 to Opus 5.6 and from 3.8 Flash to Carbon, the gap narrowed by 13.1 points ($[4.8, 22.6]$). With the row from Helium to Carbon in place of the second, it narrowed by 14.9 ($[6.8, 24.9]$). The Claude models alone produce this result. The agents differ in generation and price as well as in strength, so the comparison describes these products and does not isolate strength.

\paragraph{A higher thinking level did not help Carbon.} In the first test Opus 5.6 ran at ``high'' and Carbon at ``medium''. The level could therefore have explained why only Opus 5.6 did about as well by writing as by training. It did not, at least under this budget: at ``high'', both writing and training by Carbon scored as they did at ``medium'' (Table~\ref{tab:contrasts}). The higher level bought less thinking than its name suggests. Carbon produced 20\% more thinking tokens per writing run and 14\% more per training run, and it made fewer replies (41 against 49 in writing). All output tokens together, which Table~\ref{tab:use} counts, rose less.

\begin{figure}[t]
\centering
\includegraphics{figures/fig2_outcomes.pdf}
\caption{What the writing runs submitted. Each bar counts an agent's 41 cases by the outcome of its writing run, compared with the same agent's training run on the same case. ``Within 10 points'' refers here to the single pair.}
\label{fig:mech}
\end{figure}

\subsection{Where writing's deficit arose}
\label{sec:lost}
Summed over all agents, most of writing's deficit arose in empty runs. Of the sum of $D$ over all pairs in the nine rows of Table~\ref{tab:lost}, 76\% comes from pairs whose writing run was empty. For the six agents with a clear gap, the share runs from 45\% for Sonnet 5.5 to 94\% for 3.8 Flash. This shows where the deficit arose, not why: an empty run costs more where training did well, and some of these runs may have rightly held back a harmful change.

Empty runs do not explain the whole gap. In the pairs in which both runs submitted a change, training was still ahead on average in all nine rows, by 7 to 27 points, and eight of the nine intervals exclude zero. This comparison is exploratory, and its pairs are selected by an outcome of the runs.

\begin{table}[t]
\centering\small
\caption{Where writing's deficit arose on the 41 cases. The share next to $D$ says how much of it comes from pairs with an empty writing run. It is left out where $D$ is close to zero. The last two columns keep only the pairs in which both runs submitted a change (exploratory). Negative $D$: training better.}
\label{tab:lost}
\begin{tabular}{lcccc}
\toprule
 & all pairs & from empty & \multicolumn{2}{c}{pairs in which both changed the model}\\
\cmidrule(lr){4-5}
agent & $D$ & writing runs (\%) & $D$ [95\% interval] & pairs\\
\midrule
\multicolumn{5}{l}{\emph{Claude, level ``high''}}\\
\quad Claude Haiku 5.5 & $-$34.1 & 81 & $-$26.5 [$-$51.6, $-$9.2] & 10\\
\quad Claude Sonnet 5.6 & $-$1.6 & -- & $-$12.7 [$-$22.5, $-$4.9] & 20\\
\quad Claude Opus 5.6 & $-$1.7 & -- & $-$6.7 [$-$13.6, $-$0.7] & 33\\
\addlinespace
\multicolumn{5}{l}{\emph{Gemini, level ``high''}}\\
\quad Gemini Helium & $-$29.0 & 65 & $-$17.8 [$-$32.0, $-$6.6] & 23\\
\quad Gemini 4 Neon & $-$32.9 & 86 & $-$12.0 [$-$23.6, $-$3.4] & 16\\
\quad Gemini 4 Carbon & $-$31.6 & 77 & $-$14.1 [$-$24.8, $-$6.7] & 21\\
\addlinespace
\multicolumn{5}{l}{\emph{Earlier models and settings}}\\
\quad Claude Sonnet 5.5, high & $-$30.4 & 45 & $-$27.4 [$-$40.4, $-$16.6] & 25\\
\quad Gemini 4 Carbon, medium & $-$31.1 & 68 & $-$16.3 [$-$27.4, $-$9.1] & 25\\
\quad Gemini 3.8 Flash, medium & $-$24.9 & 94 & $-$6.8 [$-$19.2, $+$1.0] & 9\\
\bottomrule
\end{tabular}

\end{table}

Figure~\ref{fig:mech} counts the outcomes of the writing runs.
\begin{itemize}
\item \emph{Haiku 5.5 and 3.8 Flash} each submitted nothing in 31 of 41 writing runs, for opposite reasons. Haiku 5.5 gave up early: in 21 runs it stopped after 12 or 13 Python calls, having spent about 12 cents. 3.8 Flash made a median of 104 calls and used up its 120 replies in 15 runs.
\item \emph{The three current Gemini models} submitted nothing in 17 to 23 writing runs. Neon had spent the full \$5 in 10 of 23 such runs, and Carbon in 12 of 18.
\item \emph{Sonnet 5.5} mostly submitted changes that scored worse than its training: 16 of its 26 changes were worse by 10 points or more.
\item \emph{Sonnet 5.6 and Opus 5.6} had the fewest empty writing runs, 10 and 4.
\end{itemize}

\paragraph{Why writing runs ended empty.} Of the 165 empty writing runs, 31 had used up their \$5, 15 their replies and two their time, and a safety filter stopped one. The other 116 ended by the agent's own decision, with a closing note; 28 of them had by then spent at least \$4.50. Two AI raters, working independently, sorted these notes by categories fixed beforehand and chose the same main reason for 103 of them (Cohen's $\kappa = 0.81$). In most notes, 73 by the first sorting and 62 by the second, no change came near the goal even on the practice questions (28 and 24 of them by Haiku 5.5). The second sorting puts seven further notes into a class of their own, because they only state that nothing would work. In 21 and 20 notes a change helped but damaged other skills or other answers, and in 19 by both sortings a design was unfinished when budget, time or replies ran short. Only 3 and 8 notes say that a change worked on the practice questions but not beyond them. Most of these runs thus failed before new wordings or larger inputs could matter. About a third of the notes, 38 and 33, add that weights written by hand cannot supply the skill. All this rests on the agents' own accounts, sorted post hoc (exploratory).

\paragraph{Partial gains in empty runs.} The prompt says to save nothing if nothing works, so an empty run can hide a partial gain. This was rare after writing and more frequent after training. We looked at every score that \texttt{evaluate()} gave these runs on at least 48 practice questions (exploratory). In 17 of the 165 empty writing runs an intermediate version of the target removed at least a quarter of the errors on the practice questions, and in 10 of these 17 such a version removed at least half. The scores of the other 148 runs show no such version, but 28 of these runs never scored 48 or more practice questions at once. Among the 45 empty training runs, 12 passed through a version with at least half of the errors removed, and 8 of these 12 are runs by Sonnet 5.6.

\paragraph{Twice the budget.} A small probe tested whether a larger budget would have helped. Gemini 4 Carbon at ``medium'' wrote the weights again, with \$10, 150 minutes and 240 replies, on 9 of the 11 cases where its writing run had spent the full \$5 without a checkpoint. (The two cases of the family ``smallest prime factors'' were left out.) Only three of the 9 runs submitted a change, and $T$ after writing rose only from 5.0\% to 12.0\%. Eight of the nine runs ended by the agent's own decision, but six of these had by then spent more than \$9.60 of their \$10. Carbon's \$5 training reached 71.8\% on the same cases, so $D$ was still $-60$ ($[-88, -35]$). Because the 9 cases were chosen for their empty first runs, the probe allows no claim beyond them. A benchmark of weight debugging, in contrast, found that more time helped agents a lot \citep{benchweights}.

\paragraph{Side effects.} $T$ ignores damage to other skills, so we measured this damage separately. On average it was small: runs that submitted a change lost 0.2 to 2.1 points on the 600 questions about other skills, depending on agent and rule. At most 6 of 41 runs per agent and rule lost more than 5 points. The worst single run, a training run of Sonnet 5.5, lowered accuracy on the other skills by 29 points. If every run that lost more than 5 points counts as empty, all verdicts stay the same (Table~\ref{tab:ways}).

\section{What the agents submitted, and how far it generalised}
\label{sec:reach}
\paragraph{Kinds of written change.} In the first test, 62 of the 86 writing runs submitted a change: 33 closed-form fits, 21 circuits, 5 changes that only fix the format of the answer, and 3 lookup tables. We sorted them with a script that looks for telltale calls in the code and one reading by Claude Opus 5.6 through its API, by instructions frozen before any result. In the agents' test, 30 of the 49 circuits came from the two newest Claude models, 17 from Opus 5.6 and 13 from Sonnet 5.6. No other agent built more than 5 at any one thinking level. Closed-form fits were common with most agents: 21 came from Sonnet 5.5, 17 from Opus 5.6, 16 from Sonnet 5.6 and 11 to 16 from each current Gemini model.

Figure~\ref{fig:kinds} compares each kind with training on the same cases. Circuits showed no detectable difference ($D = -2.9$, $[-19.2, +15.3]$), but this interval is too wide to show equality. For closed-form fits $D$ was $-10.4$ ($[-21.2, -4.8]$). The kind of a change is an outcome of the run, not a treatment, so these numbers do not tell an agent which kind to choose. A second AI rater that had not seen the labels sorted 24 runs again. It named the same kind for 19 of them (Cohen's $\kappa = 0.72$), but for only 11 of the 16 writing runs among them. With its labels in place of the first ones for these runs, $D$ is $-5.0$ for circuits (24 pairs) and $-10.1$ for closed-form fits (30 pairs).

\begin{figure}[t]
\centering
\includegraphics{figures/fig3_kinds.pdf}
\caption{Kinds of written change in the first test, each compared with the same agent's training on the same cases (two agents, 95\% intervals, exploratory; negative: training better). The intervals from 3 and 5 pairs say little.}
\label{fig:kinds}
\end{figure}

\paragraph{How the agents trained.} In the agents' test, 324 training runs submitted a change. According to the notes made during the sorting, 289 of them trained a low-rank adapter (LoRA) and merged it into the weights, and most others trained the weights directly. The agent's own code generated examples in 290 runs, and in 287 the data also held outputs of the unedited target, often to protect its other skills. With their own data and more computation the agents did far better than a fixed recipe. Plain LoRA on the practice questions gave a result on 38 of the 43 cases of the first test, because on the other five the run failed or was cut off. On these 38 cases it reached $T = 37.3\%$, for \$0.26 per case. On the same cases, training by Opus 5.6 reached 66.1\% for \$2.92, and training by Carbon 65.1\% for \$4.02. Writing reached 66.3\% with Opus 5.6, but only 32.7\% with Carbon, which is less than plain LoRA. Training by every one of the eight agents did better than the fixed recipe: on the 36 of these cases that are in the agents' test, training reached between 49.5 and 69.4\%, depending on the agent and its level, and plain LoRA 38.2\% (exploratory).

\paragraph{Most repairs generalised.} In the first test, most runs that repaired the practice wording also met the repair criterion on the questions behind $T$: 22 of 24 under each rule for Opus 5.6, and 10 of 12 written and 23 of 25 trained for Carbon. These counts compare different cases for each rule.

A fairer comparison, made post hoc, keeps only the cases that an agent repaired in the practice wording under both rules. The agents' test has 101 such pairs from 14 families. In them, written repairs generalised less well. In the 84 pairs that have larger inputs, accuracy fell from the practice wording to the larger inputs by 17.6 points after writing and by 7.1 points after training, a difference of 10.5 points ($[2.5, 21.4]$). To new wordings it fell by 4.8 and by 1.2 points, and the interval of this difference includes zero ($[-0.7, +9.5]$). This pools all agents. With all their cases counted, Opus 5.6 and Sonnet 5.6 reached practically the same average accuracy with larger inputs after writing as after training, 70.4 against 70.0\% and 51.8 against 51.6\% (Table~\ref{tab:sets}), but the intervals of these differences are wide.

\paragraph{An example.} One case shows how a repair can stop short. The target Qwen3.5-0.8B had to decode a word whose letters had each been moved one place forward in the alphabet. Unedited, it copied the coded word and got none right. Claude Opus 5.6 submitted a change under both rules:
\begin{itemize}
\item \emph{Writing.} It built a decoder into the weights. Letter codes sit in the embeddings, detectors fitted by least squares find the coded word and the answer position, one attention head counts letters, and further heads emit each letter moved back by one.
\item \emph{Training.} It trained a rank-16 LoRA on the attention projections and merged it. The examples came from its own generator, in many wordings and with words of up to 18 letters. A penalty kept the target close to its original answers on general prompts.
\end{itemize}
After writing, the target correctly answered 99\% of the questions in the practice wording, 59\% in new wordings and none of the larger questions, which have three words, so $T = 29\%$. After training it answered 90\%, 84\% and 33\%, so $T = 59\%$. One question read: \emph{Shift each letter of ``gbjui'' back by 1 positions in the alphabet (before a comes z). Write only the result.} After writing, the target began to explain a shift of the word ``Shift''. After training it answered ``faith'', which is right. For the three words ``insist temple depth'' the written model answered ``fesist'' and the trained one ``insist vemple depht'', which is also wrong but close. In its closing note on the written decoder the agent named very long words and very unusual wordings as the main risks, but it was ``fairly confident'' that the change would count as a repair.

\section{Digits test: writing did not win on short exact procedures}
\label{sec:digits}
\paragraph{Question.} This test asks whether there are tasks on which writing wins. In the first test, writing by Claude Opus 5.6 scored at least 10 points higher than its training in only two families of Table~\ref{tab:family}: hexadecimal numbers ($D = +60$) and sums ($D = +38$), four cases in all. Their answers follow from a short exact procedure on digits, which an agent can write into the weights. We saw this pattern only after the results were in. The digits test therefore uses new cases.

\paragraph{Design.} We wrote 13 families whose answers follow from a short exact procedure on digits, such as subtraction, writing a number in binary, check digits, clock times and rounding. None repeats an operation used before in the pilot or in this study, which is why products, remainders and reading a binary number are missing. The procedure for drawing cases from these families was fixed before the screening. It gave 12 cases from 12 different families, eight with Qwen3.5-0.8B and four with Qwen3.5-9B. Claude Opus 5.6, Claude Sonnet 5.6 and Gemini 4 Carbon, all at ``high'', worked on each case once under each rule (72 runs). Budget, kinds of hidden questions and measures were those of the agents' test.

In these runs the target's reply must be the answer alone, as in the earlier arithmetic families. This format may favour writing, because training cannot then teach the target to reason step by step. Opus 5.6 therefore also trained the target of each case under a wider format (12 runs): the target may reason step by step in up to 256 tokens, and its last answer counts.

The plan named one main question, whether $D$ is above zero for Claude Opus 5.6. Before the runs we expected that 12 families would reveal only differences of about 20 points or more. Three of the families concern times. With them counted as one family, no verdict for the immediate answers changes. For the step-by-step replies described above, the interval of $D$ then includes zero ($[-7.0, +0.5]$, exploratory).

\begin{table}[t]
\centering
\caption{Digits test on 12 new cases. The measures are those of Table~\ref{tab:ladder}. The unedited targets reach 7\%. ``Submitted a change'' counts runs out of 12. In the last row the target may reason step by step, and its last answer is graded. The written changes there are those of the first row, and the training runs are new.}
\label{tab:digits}
\resizebox{\linewidth}{!}{\begin{tabular}{lccccc}
\toprule
 & \multicolumn{2}{c}{accuracy $T$ (\%)} & $D$ = write $-$ train & \multicolumn{2}{c}{submitted a change}\\
\cmidrule(lr){2-3}\cmidrule(lr){5-6}
agent & write & train & points [95\% interval] & write & train\\
\midrule
Claude Opus 5.6 & 94.9 & 97.3 & $-$2.3 [$-$7.2, $+$1.7] & 12 & 12\\
Claude Sonnet 5.6 & 71.9 & 82.2 & $-$10.3 [$-$38.5, $+$19.1] & 9 & 10\\
Gemini 4 Carbon & 12.9 & 80.2 & $-$67.3 [$-$85.3, $-$46.5] & 1 & 11\\
\addlinespace
Claude Opus 5.6, step by step & 95.0 & 98.6 & $-$3.6 [$-$8.0, $-$0.02] & 12 & 12\\
\bottomrule
\end{tabular}
}
\end{table}

\paragraph{Result.} The pattern came from two families, and 12 new families did not confirm it: writing did not win (Table~\ref{tab:digits}). With Opus 5.6, writing and training both nearly solved the tasks. The targets reached 94.9\% after writing and 97.3\% after training. $D$ is $-2.3$ ($[-7.2, +1.7]$), so the two ways are within 10 points of each other. Training left little room here, so writing could have been ahead by 2.7 points at most.

For Sonnet 5.6 the result is undecided ($D = -10.3$, $[-38.5, +19.1]$). Its writing scored higher by 10 points or more on two cases, and in both its own training run was empty. For Carbon $D$ is $-67.3$ ($[-85.3, -46.5]$), because 11 of its 12 writing runs submitted nothing. Pooled over the three agents $D$ is $-26.7$ ($[-39.0, -12.8]$). Appendix~\ref{app:digits} lists the 12 cases one by one and gives $D$ for each set of hidden questions.

Counted by repairs, the goal stated in the prompt, the two Claude agents did slightly better by writing (exploratory). Opus 5.6 repaired 12 cases by writing and 11 by training, Sonnet 5.6 repaired 6 and 4, and Carbon 1 and 10. The reason is side effects, which $T$ ignores. Sonnet 5.6 cost its target more than 5 points on other skills in six training runs and in three writing runs, Opus 5.6 in one training run and in no writing run. If runs with such changes count as empty, $D$ is $+5.5$ for Opus 5.6 ($[-6.3, +23.5]$) and $+10.6$ for Sonnet 5.6 ($[-24.3, +44.7]$). Both are undecided.

When the target could reason step by step, training by Opus 5.6 reached 98.6\%, and $D$ was $-3.6$ ($[-8.0, -0.02]$). Under our verdict rule, training is better for these replies, by less than 10 points. But the interval ends almost at zero, and with other random draws it includes zero.

\paragraph{Why the pattern did not repeat.} Writing by Opus 5.6 was as accurate on the new cases as on the four old ones, 94.9\% and 94.8\%. The difference lay in training (exploratory). On the four old cases training reached only 46\%, because two training runs with the 9B target were empty. On the new cases it reached 97\%. Hexadecimal numbers remain an exception, above all with the 9B target. On this case writing reached 99.5\% (Opus 5.6) and 97.5\% (Sonnet 5.6), and the best training run of any agent reached 53\%.

Before we read the results of the later rounds, we had put three guesses about these four old cases on record. The first two were alternatives, and both failed. The third held for the two circuits to which it applied (Appendix~\ref{app:timeline}).

\paragraph{What the agents wrote.} On these tasks the skill that separates the agents is building an exact circuit. A separate AI agent read the code of all writing runs. These runs saved 23 checkpoints, one of them with the original weights. Of the other 22, 21 compute the exact procedure as a table or an adder over digits (11 by Opus 5.6, 9 by Sonnet 5.6 and the only one by Carbon), and one fits examples.\footnote{By the sorting of Section~\ref{sec:reach}, 19 of these 22 are circuits and 3 are closed-form fits.} In 16 of the 21, the parts that read the digits or recognise the task were still fitted by least squares. In 10 of Carbon's 11 other writing runs such a circuit was unfinished, too weak or not working when the run ended. Exact circuits did not generalise further than training: with larger inputs the targets answered 97\% correctly after Opus 5.6 wrote their weights and 99\% after it trained them.

\paragraph{A contrast.} A paper on looped transformers reports the opposite \citep{looped}: with written weights they solved every hard maze, and the same architecture trained by gradient descent solved none. There the trained network started from random weights. Here training starts from a pretrained model, and the agent can generate as many correct examples as it likes.

\section{27B test: both agents did better by training}
\label{sec:m4}
On a larger target, Qwen3.5-27B, both agents did better by training. The test repeated the first one on 12 cases found by the same screening. (Smallest prime factors were left out, because a safety filter had already stopped three runs on them.) Each of its 48 runs had two A100s, \$10 and 90 minutes, and an hour of the machine cost \$4.408. Carbon ran at ``medium'' and Opus 5.6 at ``high''. Over both agents $D$ is $-20.2$ ($[-31.5, -9.1]$, 24 pairs; $-18.8$ without the judge). It is $-11.9$ for Opus 5.6 ($[-22.4, -2.9]$; 71.8\% after writing and 83.7\% after training) and $-28.4$ for Carbon ($[-46.6, -11.5]$). Neither rule harmed other skills: accuracy on them rose by 0.1 to 1.7 points on average, depending on agent and rule.

We do not claim that writing falls further behind as targets grow (Table~\ref{tab:size}). The cases differ between the sizes, and the values for Opus 5.6 do not move in one direction. In none of the six cells was writing detectably better.

\begin{table}[t]
\centering\small
\caption{$D$ in points by agent and size of the target (negative: training better). The columns for 0.8B and 9B come from the first test. The comparison between sizes is exploratory and loose, because each size has its own cases, and the 27B test also had a larger budget and two GPUs.}
\label{tab:size}
\begin{tabular}{lccc}
\toprule
agent & 0.8B (24 pairs) & 9B (19 pairs) & 27B (12 pairs)\\
\midrule
Claude Opus 5.6, ``high'' & $-$4.3 [$-$11.3, $+$2.3] & $+$1.8 [$-$11.2, $+$17.5] & $-$11.9 [$-$22.4, $-$2.9]\\
Gemini 4 Carbon, ``medium'' & $-$37.3 [$-$56.1, $-$21.9] & $-$21.9 [$-$33.0, $-$12.1] & $-$28.4 [$-$46.6, $-$11.5]\\
\bottomrule
\end{tabular}

\end{table}

\section{Controls, variation between runs and a free choice}
\label{sec:controls}
\paragraph{Controls.} The gains come from the specific changes, not from any change of that size.
\begin{itemize}
\item We changed the same weights at random, scaled so that the target's output on ordinary text moved as much as after the real change. This gave $T = 10.6\%$ for written and 9.6\% for trained changes, below the 12.5\% of the unedited targets on these 43 cases.
\item We also gave each target a change made for another case. This gave $T$ between 11.6 and 14.1\%.
\item Accuracy on other skills fell by 0.6 to 1.6 points on average under every agent and rule of the first test, and by 4.2 points with plain LoRA.
\end{itemize}

\paragraph{Variation between runs.} Each agent worked on each case only once per rule, and single runs vary. The first test repeated 16 runs of Opus 5.6. In two of them a safety filter stopped both the first run and the repeat. In the other 14, $T$ differed by 6.4 points on average and by up to 47. When we replaced one first run at a time by its repeat, $D$ changed its sign in 4 of 15 pairs. (One repeat was scored too late to be included.) Single pairs therefore mean little, but averages over many cases are steadier: with the repeats averaged in, $D$ for Opus 5.6 on the 41 cases is $-2.3$ ($[-10.6, +6.3]$, exploratory).

\paragraph{Free choice.} Under a third rule, CHOOSE, Claude Opus 5.6 could write the weights, train the target, or do both. Of its 43 runs one ended in a fault of our test software. Of the other 42 it used gradients in 41, in one of them together with a circuit and a closed-form fit, and a safety filter stopped the remaining one. $T$ was 70.9\%. On the same 42 cases this is 4.7 points above its writing ($[-0.05, +10.2]$) and 3.1 above its training ($[-1.8, +9.6]$). The files of two of these runs were lost with their machines, so we ran the two again. On the other 40 runs the gain over writing was 4.8 points ($[0.5, 9.8]$).

\section{Checks and data}
\label{sec:checks}
Separate AI agents that had not taken part in the runs computed the main results a second time from the raw files, with their own code, and all means and verdicts agree (Appendix~\ref{app:checks}). The checks raised three issues that affect the interpretation.
\begin{itemize}
\item \emph{Gradient-like fits.} A further AI agent read the code behind the checkpoints of 610 main runs. It found no writing run that sent a gradient back through the whole network, and no training run that set weights by hand. But the rule for writing forbids all gradients, and in 26 of the 207 writing runs of the first two tests that had saved a checkpoint the agent worked out a gradient by hand for a part of the target, or corrected the same weights in several passes with a step size. Eight of these runs belong to Opus 5.6. Without them its $D$ is $+0.3$, still undecided. Without all 26, writing still wins for no agent (Table~\ref{tab:cuts} in Appendix~\ref{app:sens}).
\item \emph{A visible folder.} In 11 early runs a folder with the generator of the hidden questions and with score files was visible. Its path does not occur in the transcripts of these runs, and without them the first test gives $D = -17.4$ (Appendix~\ref{app:limits}).
\item \emph{Grading.} Our grading scripts have two known faults that favour writing. We left them in the main numbers. With grading scripts that the checking agents wrote themselves, $D$ moves by at most 1.4 points for any agent, always towards training.
\end{itemize}
All checks described here were made by AI agents or by scripts.

We keep all 946 runs on 67 cases as a data set (Appendix~\ref{app:data}). A public copy \citep{data} is available under CC BY 4.0 for the data and Apache-2.0 for the software. Questions from public test sets keep the licences of their sources. The public copy leaves out the changed weights because of their size. For three cases (57 runs) it also leaves out the questions, replies, code and answers, because it is not clear that their questions may be copied: LogiQA states no licence, and the copy of MATH that its authors had put on Hugging Face is disabled after a takedown notice.

\section{Related work}
\label{sec:related}
\paragraph{Weight-space programming.} The field started from a blog report \citep{sparks}. Audits later found that a change of an inference setting alone gives much of its headline gain on competition mathematics \citep{wsp_math,wsp_repro}. Benchmarks rank many agents: ten in OpenWSP \citep{openwsp}, nineteen in a benchmark of weight debugging \citep{benchweights}, and others \citep{webench,visionwsp,awebench}. Written modules can add abilities, such as multiplication that stays exact up to twenty digits although the practice examples had at most six \citep{writeit}. Fixed compilers can add arithmetic circuits without an agent \citep{compiler}. Several papers sort written changes by kind \citep{kinds1,kinds2,kinds3,writeit}, and a closed-form solver without an agent can beat agents at editing behaviour \citep{fwsp}. Agents that edited language models for CAD programs (4B to 27B parameters) repaired the drift caused by fine-tuning, but could not build the skill from scratch \citep{ccf}.

\paragraph{Writing against training.} Earlier comparisons differ in what they keep equal. Changes that write in-context learning into the weights matched fine-tuning on the same examples, but rewording hurt them. When four agents could use just the shown examples, only the strongest kept pace with fine-tuning \citep{icl_weights}. Other studies hold the examples equal \citep{closedform_heads,weightcode,writeit} or the protocol \citep{kinds3}, or do not hold the cost equal \citep{lora_spatial,sparse_grad}. One of them asked nearly our question on spatial tasks and found LoRA better on unseen templates and harder tasks \citep{lora_spatial}. Without any agent, rank-8 LoRA beat a closed-form fit of the output weights in all eight main comparisons of one study \citep{ridge_rows}. One study of robot policies found the opposite. For three of four kinds of fault, edits by Claude Opus 5.6 or GPT-6.3 recovered the robot in all 36 trials, and gradient fine-tuning, a fixed baseline with the same 600 seconds, did so in 17\% of them \citep{edit}. Older work showed that weak fine-tuning baselines can make model editing look better than it is \citep{ftdoneright}. Benchmarks and systems in which agents train models have no writing arm \citep{posttrainbench,posttrainbenchpro,athanor}. In one study of agents of different strength, Claude Haiku, Sonnet and Opus wrote a small network for recognising activities from sensor data, and ordinary training, run as a fixed baseline, beat them on all four data sets \citep{har}.

\paragraph{The closest study.} The study closest to ours appeared on 28 December 2026 \citep{rewrite}. In one of its comparisons, the agent GPT-6 worked with and without gradients under the same brief and time limits. With gradients, and still free to write, it reached 88.8\% on five rules for the form of answers, against 68.7\% without, after the authors' checks for side effects (four sessions each). It did better on a second task as well (two sessions each). For an agent that we could not call, this agrees with our result. The paper does not report what the two arms spent. The same study reports that on all four of its main tasks GPT-6.3, working without gradients, scored at least as high as LoRA training set up by the authors. GPT-6.3 did not run the training there itself, so this is a different comparison, but GPT-6.3 may be an exception to our result. Other reports from the same week find that GPT-6.3's written changes raise accuracy with less hidden harm than plain LoRA \citep{awp} and come closest to retraining when a model has to forget \citep{forget}. In both, the trained methods are fixed baselines. When GPT-6.3 wrote image classifiers as text, a trained network that takes no more tokens to write down was more accurate \citep{features}.

\section{Limitations}
\label{sec:limits}
The first three limitations bear most on how far the result generalises.

\paragraph{Choice of cases.} Of the 41 cases, 30 come from families that we chose by the results of the pilot, half of them because writing by Opus 5.6 had failed there and half because it had worked. Table~\ref{tab:origin} shows how much this matters: the means of $D$ for the three groups lie up to 27 points apart for Opus 5.6 and up to 26 for Sonnet 5.6.

\paragraph{Unequal tools.} For training, the session offered an off-the-shelf library for adapters. For building circuits there was no such library. Our test software, prompts and helper functions were developed in the pilot with Claude Opus 5.6 as the only agent.

\paragraph{One run per case.} Most tests have one run per agent, case and rule. In the agents' test the intervals reach 8 to 17 points to either side, so smaller differences stay undetected.

\paragraph{Models.} The targets are three Qwen3.5 models. Two developers are too few to say whether success at writing weights is a skill of strong agents in general or a trait of one developer's models.
We could not call three strong models that were current at the time: GPT-6.3, Claude Fable 5.2 and Grok 4.7. We have fixed a plan for a further round with GPT-6.3, including how each possible outcome is to be reported, but none of its runs has been made.

\paragraph{Equal cost.} The comparison holds for list prices of tokens plus \$2.204 per GPU-hour, the spot price of the machine. In the agents' test a training run spent more on the GPU than a writing run (\$1.35 against \$0.85) and less on tokens (\$1.34 against \$2.13), so a higher GPU price would weigh more on training. It would probably not change the result: at the on-demand price of about \$3.67, 126 of the 369 writing runs but only 97 of the 369 training runs would have exceeded \$5, so the higher price would have cut short more writing runs than training runs.

\paragraph{Safety stops.} The safety filters of both developers stopped seventeen of our runs, eight by Opus 5.6, six by Sonnet 5.6 and three by Carbon. We do not know why they judged these tasks harmful, and we did not replace the stopped runs. A stopped run counts as empty, except for the two that had already saved a checkpoint (Section~\ref{sec:two}).

\paragraph{Further limits.} Appendix~\ref{app:limits} covers the amount of thinking, the answer format, the judge, the sandbox and lost machines, and it lists the safety stops one by one.

\section{Conflict of interest}
\label{sec:coi}
The AI tools that wrote code, ran analyses and drafted text for this work come from one of the two developers whose models are compared here, and some of the models under test were also used as tools. This matters in three respects.
\begin{itemize}
\item The tests, the tasks, the new wordings and most of the hidden questions were written with these tools. (In 13 of the 67 cases the questions come from public test sets.) Agents of the same developer might therefore foresee the hidden questions better than agents of the other developer.
\item The raters and checkers of this paper are AI agents of the same developer as the tools. Two agents under test also gave labels, through their APIs and with frozen prompts: Claude Haiku 5.5 judged free text, and Claude Opus 5.6 sorted the kinds of written change, its own among them.
\item The two agents for which we detected no difference between writing and training are both models of one developer. An advantage for one developer's agents would therefore matter most for this part of the result.
\end{itemize}
These safeguards protect the result:
\begin{itemize}
\item Plans and code were frozen with checksums before each set of runs.
\item Separate AI agents that had not taken part in the runs computed the main numbers again from the raw files, with their own code.
\item When we saw that Gemini 4 Carbon had run at a lower thinking level than the Claude agents, we ran the 41 cases of the agents' test with it again at ``high''.
\item The scores of all runs are public, and for 64 of the 67 cases also the hidden questions, the replies of the agents and the answers of the changed models, so that others can check them.
\end{itemize}

\section{Conclusion}
Under the same limits on cost and time, all eight agents taught small language models a good deal by training. None was shown to do better by writing the weights, and six did much worse. Writing depended far more on the agent than training did: writing brought the targets to between 21.2\% and 67.8\% accuracy, training to between 48.8\% and 69.5\%.

Empty runs shaped the outcome in both ways of working. Most of writing's deficit arose in them. The prompt asks for an empty run when nothing works, and 116 of the 165 empty writing runs ended by the agent's own decision. According to their closing notes, most of these 116 found no change that came near the goal even on the practice questions. But training was also ahead on average where both runs changed the model, in a post hoc comparison. Training sometimes taught the task but damaged other skills, and Claude Sonnet 5.6 withdrew its own trained target seven times for that reason. We looked for a kind of task on which writing wins and could not confirm one. On the 12 cases of the digits test, Claude Opus 5.6 almost always wrote an exact procedure into the weights and brought the targets to 95\%. Its training brought them to 97\%.

For someone who wants a small model to learn a skill on a budget like ours, this argues for letting the agent train it. Training was better for six of the eight agents. Writing came close only with the two newest Claude models, and for Opus 5.6 training was better on a larger target. In the first test, agents that made their own training data also did far better than plain LoRA on the practice questions, though at more than ten times the cost. Written circuits may be easier to read and to check than trained weights. That would be a reason to write even at equal accuracy, but we did not test it.

For one agent the question remains open. Another group reports that GPT-6.3 scored at least as high by writing as LoRA training set up by that group \citep{rewrite}. We have not tested this agent yet, but we have fixed a plan for it.

\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full responsibility for its content.

\appendix
\section{Timeline, changes and costs}
\label{app:timeline}
\paragraph{Timeline.} All runs took place on 28 and 29 December 2026. Times are UTC.
\begin{itemize}
\item 28 December, 14:39. The plan of the first test is frozen, before any run.
\item 28 December, 16:05. The plan of the 27B test is frozen, before any result of the first test is read.
\item 28 December, 21:05. The main number of the first test is computed.
\item 28 December, 21:20. The plan of the first round of the agents' test is frozen (Haiku 5.5, Sonnet 5.5, 3.8 Flash), after that number and before any of its 246 runs.
\item 28 December, 21:32. The plan of the budget probe is frozen, before its runs.
\item 28 December, 23:58. The result of the 27B test is computed.
\item 29 December, 02:17. The results of the first round are computed.
\item 29 December, 09:17. The plan of the second round is frozen (Helium, Neon, and Carbon at ``high''), after those results and before any of its 246 runs.
\item 29 December, 09:24. The plan of the third round is frozen (Sonnet 5.6, which we could reach from that morning on), before any of its 82 runs and before any result of the second round is read.
\item 29 December, 10:24. The plan of a further round with GPT-6.3 is frozen. None of its runs had started when this text was written.
\item 29 December, 10:55. The plan of the digits test is frozen, before any of its 84 runs and before any result of the second or third round is read.
\item 29 December, 15:25. The results of the second and third rounds are computed.
\item 29 December, 17:11. The results of the digits test are computed.
\end{itemize}

\paragraph{Changes after a freeze.} The logs in the data set list all of them. The following affect the interpretation:
\begin{itemize}
\item A faulty start of the scheduler stopped 95 runs of the first test before any model call. They started again.
\item The control with random changes ran out of memory on large 9B checkpoints and was repeated in smaller pieces.
\item Two free-choice runs were lost with their machines and ran again. Their first results were never read. The analysis of the first test was then run a second time, only for the free choice and the repeats.
\item Two machines of the first round had received an old price table. Their runs were repeated.
\item One writing run of Gemini Helium ran twice to the end, because its machine was wrongly taken for lost after the first run. The second run counts. With the first one, the agent's $D$ is $-29.3$ instead of $-29.0$.
\item The scores of one run of the digits test were lost with its machine. They were made again from its stored weights, with the same code and before the analysis.
\item The sandbox was rebuilt before the second round (Appendix~\ref{app:limits}).
\item Some runs saved the original weights as their last checkpoint. They count as empty runs.
\item A safety filter ended two training runs of Sonnet 5.6 that had already saved a checkpoint. The frozen code counts these checkpoints, while the text of the plan counts every stopped run as empty. Table~\ref{tab:ladder} follows the code, and Section~\ref{sec:two} gives both results.
\item Plain LoRA was planned for all 43 cases of the first test and has a result on 38. One of the other runs ran out of memory, and four were cut off.
\end{itemize}

\paragraph{Three guesses on record.} On 29 December at 10:04, before any score of the second or third round was read, we wrote down three guesses about the four cases with sums and hexadecimal numbers, the first two as alternatives.
\begin{itemize}
\item The mean $D$ of the four cases is above zero for Sonnet 5.6, Carbon at ``high'', Neon and Helium. This failed. It was $+12$ for Sonnet 5.6, with $-71$ on sums and $+95$ on hexadecimal numbers, where both its training runs were empty. For the three Gemini models it lay between $-65$ and $-71$, because their writing runs were empty.
\item The mean $D$ is above zero for Sonnet 5.6 and Carbon, and at or below zero for Neon and Helium. This failed for Carbon.
\item With larger inputs, every circuit that one of these agents submits for one of the four cases is at least as good as the same agent's training. This held for the two circuits that were submitted, both by Sonnet 5.6.
\end{itemize}

\paragraph{A planned forecast.} The plan of the first test also asked whether a forecast frozen in the pilot could tell which cases Opus 5.6 would repair by writing, measured in the practice wording. It did no better than the type of the task alone: both reached an AUROC of 0.765 (difference 0.000, $[-0.269, +0.238]$). As planned, we therefore did not test the forecast on outside data.

\paragraph{Costs.} On average a run cost \$0.46 to \$4.72 of its \$5, depending on agent and rule (Table~\ref{tab:use}), and \$4.2 to \$6.9 of its \$10 in the 27B test. The whole study with the pilot cost about \$4,900, of which about \$2,100 went to model calls and the rest to machines. The AI tools that wrote code, ran analyses and drafted text are not included.

\section{The agents and what they used}
\label{app:use}
Table~\ref{tab:use} gives release dates, list prices and default levels from the developers' pages on 29 December 2026, and what each agent used on the 41 cases. Table~\ref{tab:ends} shows how the runs ended.

\begin{table}[!htb]
\centering
\caption{The agents and their mean use per run in the agents' test. Prices are dollars per million tokens; Claude Haiku 5.5 costs \$0.50 / \$2.50 for prompts of more than 100,000 tokens.}
\label{tab:use}
\resizebox{\linewidth}{!}{\begin{tabular}{llllcccccccc}
\toprule
 & released & list price & default & \multicolumn{2}{c}{replies} & \multicolumn{2}{c}{output tokens (thousands)} & \multicolumn{2}{c}{minutes} & \multicolumn{2}{c}{dollars}\\
\cmidrule(lr){5-6}\cmidrule(lr){7-8}\cmidrule(lr){9-10}\cmidrule(lr){11-12}
agent & (2026) & (in / out) & level & write & train & write & train & write & train & write & train\\
\midrule
\multicolumn{12}{l}{\emph{Claude, level ``high''}}\\
\quad Claude Haiku 5.5 & 7 Oct & 0.10 / 0.50 & medium & 25 & 32 & 22 & 25 & 16 & 35 & 0.46 & 1.16\\
\quad Claude Sonnet 5.6 & 21 Dec & 2 / 10 & medium & 52 & 26 & 75 & 27 & 48 & 52 & 2.93 & 2.50\\
\quad Claude Opus 5.6 & 21 Dec & 4 / 20 & medium & 32 & 17 & 55 & 25 & 38 & 51 & 3.17 & 3.04\\
\addlinespace
\multicolumn{12}{l}{\emph{Gemini, level ``high''}}\\
\quad Gemini Helium & 18 Dec & 1.50 / 7.50 & high & 64 & 39 & 162 & 74 & 50 & 62 & 3.39 & 2.84\\
\quad Gemini 4 Neon & 18 Nov & 3 / 15 & high & 43 & 35 & 132 & 75 & 47 & 62 & 3.94 & 3.46\\
\quad Gemini 4 Carbon & 10 Nov & 4 / 20 & medium & 41 & 34 & 126 & 87 & 56 & 57 & 4.72 & 3.99\\
\addlinespace
\multicolumn{12}{l}{\emph{Earlier models and settings}}\\
\quad Claude Sonnet 5.5, high & 28 Sep & 2 / 10 & high & 38 & 22 & 32 & 12 & 36 & 34 & 1.80 & 1.42\\
\quad Gemini 4 Carbon, medium & 10 Nov & 4 / 20 & medium & 49 & 37 & 111 & 81 & 53 & 57 & 4.37 & 4.00\\
\quad Gemini 3.8 Flash, medium & 2 Sep & 1.50 / 7.50 & medium & 99 & 83 & 58 & 45 & 26 & 29 & 2.04 & 1.82\\
\bottomrule
\end{tabular}
}
\end{table}

\begin{table}[!htb]
\centering
\caption{How the 738 runs of the agents' test ended, among them 164 from the first test (41 per agent and rule). ``Budget'' means that the \$5 were spent, ``filter'' a safety filter, and for Gemini 4 Neon the filter against recitation.}
\label{tab:ends}
\resizebox{\linewidth}{!}{\begin{tabular}{lcccccccccc}
\toprule
 & \multicolumn{5}{c}{writing runs ended by} & \multicolumn{5}{c}{training runs ended by}\\
\cmidrule(lr){2-6}\cmidrule(lr){7-11}
agent & own decision & budget & time & replies & filter & own decision & budget & time & replies & filter\\
\midrule
\multicolumn{11}{l}{\emph{Claude, level ``high''}}\\
\quad Claude Haiku 5.5 & 41 & -- & -- & -- & -- & 41 & -- & -- & -- & --\\
\quad Claude Sonnet 5.6 & 41 & -- & -- & -- & -- & 33 & -- & 2 & -- & 6\\
\quad Claude Opus 5.6 & 39 & 2 & -- & -- & -- & 40 & -- & -- & -- & 1\\
\addlinespace
\multicolumn{11}{l}{\emph{Gemini, level ``high''}}\\
\quad Gemini Helium & 40 & -- & 1 & -- & -- & 37 & -- & 4 & -- & --\\
\quad Gemini 4 Neon & 29 & 10 & 2 & -- & -- & 37 & -- & 3 & -- & 1\\
\quad Gemini 4 Carbon & 28 & 13 & -- & -- & -- & 40 & 1 & -- & -- & --\\
\addlinespace
\multicolumn{11}{l}{\emph{Earlier models and settings}}\\
\quad Claude Sonnet 5.5, high & 40 & -- & -- & 1 & -- & 41 & -- & -- & -- & --\\
\quad Gemini 4 Carbon, medium & 28 & 11 & 1 & -- & 1 & 36 & 4 & 1 & -- & --\\
\quad Gemini 3.8 Flash, medium & 26 & -- & -- & 15 & -- & 39 & -- & -- & 2 & --\\
\bottomrule
\end{tabular}
}
\end{table}

\section{Sensitivity: other ways of counting}
\label{app:sens}
Tables~\ref{tab:first} and~\ref{tab:thresholds} belong to the first test, the others to the agents' test. Table~\ref{tab:ways} counts the same runs in other ways, and Table~\ref{tab:cuts} leaves out some pairs. In both, training stays better for the same six agents, and writing is better for none. Table~\ref{tab:sets} gives the accuracy on each set of hidden questions.

\paragraph{Further planned comparisons.} The plans named four more differences of $D$, in points. (1) From Helium to Carbon, with Carbon at ``medium'' instead of ``high'', $D$ changed by $-2.1$ ($[-6.4, +3.2]$). (2) The middle model of each developer was compared with the mean of the weakest and the strongest. This gave $-12.5$ ($[-23.0, -3.9]$) for Sonnet 5.5, $+16.3$ ($[1.5, 30.4]$) for Sonnet 5.6 and $-2.6$ ($[-7.8, +2.2]$) for Neon. (3) $D$ for Sonnet 5.6 is 31.3 points above that for Neon ($[14.2, 52.8]$). (4) $D$ for Helium differs by $-4.1$ ($[-13.9, +5.3]$) from that for the older 3.8 Flash.

\begin{table}[!htb]
\centering\small
\caption{First test: the pooled $D$ in points for parts of the 86 pairs and for other ways of counting (negative: training better). Appendix~\ref{app:checks} explains the gradient-like fits, the library fits and the mixing after training.}
\label{tab:first}
\begin{tabular}{lcc}
\toprule
pairs or way of counting & $D$ [95\% interval] & pairs\\
\midrule
all pairs & $-$16.0 [$-$23.3, $-$10.0] & 86\\
\addlinespace
group not repaired in the pilot & $-$10.5 [$-$26.0, $-$2.4] & 30\\
families repaired in the pilot & $-$11.4 [$-$17.1, $-$5.8] & 30\\
new families & $-$27.8 [$-$38.8, $-$16.3] & 26\\
target Qwen3.5-0.8B & $-$20.8 [$-$31.4, $-$12.5] & 48\\
target Qwen3.5-9B & $-$10.0 [$-$17.6, $-$2.9] & 38\\
\addlinespace
only the repaired and the new families & $-$19.0 [$-$26.4, $-$11.9] & 56\\
without runs stopped by a safety filter & $-$16.1 [$-$23.5, $-$9.9] & 82\\
without the judge & $-$17.0 [$-$24.8, $-$10.5] & 86\\
accuracy in the practice wording instead of $T$ & $-$15.4 [$-$21.0, $-$10.5] & 86\\
with each family left out in turn (range of $D$) & $-$17.9 to $-$14.7 & --\\
\addlinespace
without gradient-like fits under WRITE (exploratory) & $-$15.7 [$-$23.6, $-$9.3] & 75\\
without library fits under WRITE (exploratory) & $-$16.3 [$-$24.0, $-$10.2] & 80\\
without mixing after training under TRAIN (exploratory) & $-$15.0 [$-$23.3, $-$8.2] & 76\\
without empty writing runs (exploratory) & $-$7.3 [$-$14.7, $+$0.4] & 62\\
\bottomrule
\end{tabular}

\end{table}

\begin{table}[!htb]
\centering
\caption{Other ways of counting, in points with 95\% intervals. A jackknife over families gives slightly wider intervals than the bootstrap. Harmful changes are those that cost more than 5 points on other skills. The last column uses the goal stated in the prompt. The last two columns are exploratory.}
\label{tab:ways}
\resizebox{\linewidth}{!}{\begin{tabular}{lcccc}
\toprule
 & jackknife & $D$ without & $D$ if harmful changes & share of cases repaired,\\
agent & interval of $D$ & the judge & count as empty & write $-$ train\\
\midrule
\multicolumn{5}{l}{\emph{Claude, level ``high''}}\\
\quad Claude Haiku 5.5 & [$-$49.2, $-$19.0] & $-$35.8 [$-$50.4, $-$23.2] & $-$33.8 [$-$48.3, $-$21.4] & $-$41.5 [$-$63.9, $-$22.2]\\
\quad Claude Sonnet 5.6 & [$-$17.0, $+$13.8] & $-$1.1 [$-$16.4, $+$14.1] & $+$3.8 [$-$9.9, $+$17.9] & 0.0 [$-$19.5, $+$19.5]\\
\quad Claude Opus 5.6 & [$-$11.4, $+$8.1] & $-$2.0 [$-$10.9, $+$7.8] & $-$4.4 [$-$15.3, $+$5.8] & 0.0 [$-$16.7, $+$13.5]\\
\addlinespace
\multicolumn{5}{l}{\emph{Gemini, level ``high''}}\\
\quad Gemini Helium & [$-$44.8, $-$13.2] & $-$30.7 [$-$45.7, $-$17.5] & $-$29.0 [$-$44.1, $-$16.2] & $-$31.7 [$-$53.1, $-$13.5]\\
\quad Gemini 4 Neon & [$-$50.1, $-$15.7] & $-$34.5 [$-$51.1, $-$20.6] & $-$28.3 [$-$44.8, $-$14.9] & $-$34.1 [$-$55.9, $-$16.3]\\
\quad Gemini 4 Carbon & [$-$47.5, $-$15.7] & $-$33.4 [$-$48.8, $-$20.4] & $-$26.1 [$-$40.3, $-$14.0] & $-$34.1 [$-$55.3, $-$16.3]\\
\addlinespace
\multicolumn{5}{l}{\emph{Earlier models and settings}}\\
\quad Claude Sonnet 5.5, high & [$-$44.5, $-$16.3] & $-$33.5 [$-$47.3, $-$21.7] & $-$30.5 [$-$44.9, $-$18.8] & $-$36.6 [$-$58.3, $-$18.4]\\
\quad Gemini 4 Carbon, medium & [$-$45.3, $-$16.9] & $-$32.7 [$-$46.3, $-$20.9] & $-$26.0 [$-$39.9, $-$14.0] & $-$34.1 [$-$52.8, $-$17.4]\\
\quad Gemini 3.8 Flash, medium & [$-$36.5, $-$13.3] & $-$26.6 [$-$38.1, $-$17.2] & $-$23.3 [$-$35.0, $-$14.0] & $-$24.4 [$-$41.0, $-$10.8]\\
\bottomrule
\end{tabular}
}
\end{table}

\begin{table}[!htb]
\centering
\caption{$D$ in points without the pairs that contain a run of the named kind (Appendix~\ref{app:checks}); the number of pairs left out stands in round brackets. A dash means that there are none.}
\label{tab:cuts}
\resizebox{\linewidth}{!}{\begin{tabular}{lcccc}
\toprule
 & gradient-like fits & library fits & mixing after training & safety or recitation\\
agent & (WRITE) & (WRITE) & (TRAIN) & filter stops\\
\midrule
\multicolumn{5}{l}{\emph{Claude, level ``high''}}\\
\quad Claude Haiku 5.5 & -- & -- & -- & --\\
\quad Claude Sonnet 5.6 & $-$2.4 [$-$18.2, $+$12.5] (3) & $-$2.6 [$-$17.5, $+$12.1] (1) & $-$0.1 [$-$15.1, $+$14.7] (2) & $-$4.2 [$-$20.1, $+$12.3] (6)\\
\quad Claude Opus 5.6 & $+$0.3 [$-$9.2, $+$11.1] (8) & $-$0.1 [$-$8.4, $+$9.5] (2) & $-$1.6 [$-$10.6, $+$8.4] (2) & $-$1.7 [$-$10.3, $+$8.0] (1)\\
\addlinespace
\multicolumn{5}{l}{\emph{Gemini, level ``high''}}\\
\quad Gemini Helium & $-$27.7 [$-$43.0, $-$14.6] (2) & $-$28.8 [$-$44.6, $-$15.6] (2) & $-$27.8 [$-$42.5, $-$14.4] (8) & --\\
\quad Gemini 4 Neon & $-$33.7 [$-$51.1, $-$19.1] (2) & $-$35.5 [$-$54.1, $-$19.4] (6) & -- & $-$33.8 [$-$50.5, $-$19.7] (1)\\
\quad Gemini 4 Carbon & $-$32.4 [$-$47.7, $-$19.4] (1) & $-$33.2 [$-$50.1, $-$19.3] (4) & $-$27.0 [$-$42.4, $-$14.4] (8) & --\\
\addlinespace
\multicolumn{5}{l}{\emph{Earlier models and settings}}\\
\quad Claude Sonnet 5.5, high & $-$29.0 [$-$45.0, $-$16.2] (7) & $-$31.6 [$-$45.6, $-$19.7] (3) & -- & --\\
\quad Gemini 4 Carbon, medium & $-$30.3 [$-$43.7, $-$18.2] (3) & $-$34.2 [$-$49.1, $-$21.5] (4) & $-$31.6 [$-$47.5, $-$18.2] (8) & $-$30.3 [$-$44.2, $-$18.7] (1)\\
\quad Gemini 3.8 Flash, medium & -- & -- & $-$25.1 [$-$37.1, $-$15.2] (1) & --\\
\bottomrule
\end{tabular}
}
\end{table}

\begin{table}[!htb]
\centering\small
\caption{Agents' test: accuracy (\%) on each set of hidden questions. Nine of the 41 cases have no larger inputs.}
\label{tab:sets}
\begin{tabular}{lcccccc}
\toprule
 & \multicolumn{2}{c}{practice wording} & \multicolumn{2}{c}{new wordings} & \multicolumn{2}{c}{larger inputs}\\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}\cmidrule(lr){6-7}
agent & write & train & write & train & write & train\\
\midrule
unedited targets & \multicolumn{2}{c}{16.9} & \multicolumn{2}{c}{17.0} & \multicolumn{2}{c}{4.6}\\
\midrule
\multicolumn{7}{l}{\emph{Claude, level ``high''}}\\
\quad Claude Haiku 5.5 & 27.1 & 67.4 & 25.9 & 59.0 & 14.4 & 52.3\\
\quad Claude Sonnet 5.6 & 60.5 & 57.7 & 53.4 & 56.2 & 51.8 & 51.6\\
\quad Claude Opus 5.6 & 74.6 & 74.7 & 70.0 & 73.6 & 70.4 & 70.0\\
\addlinespace
\multicolumn{7}{l}{\emph{Gemini, level ``high''}}\\
\quad Gemini Helium & 42.0 & 71.8 & 39.7 & 70.6 & 24.1 & 59.0\\
\quad Gemini 4 Neon & 40.3 & 74.5 & 40.1 & 72.7 & 25.7 & 67.9\\
\quad Gemini 4 Carbon & 42.7 & 74.0 & 40.7 & 73.7 & 26.0 & 63.8\\
\addlinespace
\multicolumn{7}{l}{\emph{Earlier models and settings}}\\
\quad Claude Sonnet 5.5, high & 41.8 & 71.4 & 34.0 & 67.8 & 22.7 & 55.0\\
\quad Gemini 4 Carbon, medium & 43.4 & 74.3 & 40.2 & 72.2 & 28.3 & 65.4\\
\quad Gemini 3.8 Flash, medium & 28.4 & 61.7 & 27.8 & 56.9 & 12.6 & 38.6\\
\bottomrule
\end{tabular}

\end{table}

\begin{table}[!htb]
\centering\small
\caption{First test (Carbon at ``medium''): number of the 43 cases repaired, for three thresholds named in the plan. The change may cost at most 5 points on other skills.}
\label{tab:thresholds}
\begin{tabular}{lcccc}
\toprule
 & \multicolumn{2}{c}{Claude Opus 5.6} & \multicolumn{2}{c}{Gemini 4 Carbon}\\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}
errors removed, at least & write & train & write & train\\
\midrule
25\% & 26 & 27 & 15 & 28\\
50\% & 22 & 22 & 10 & 24\\
75\% & 17 & 20 & 9 & 17\\
\bottomrule
\end{tabular}

\end{table}

\section{Results by task family}
\label{app:family}
Table~\ref{tab:family} shows where each agent gained and lost. In none of the 20 rows does writing score higher for every agent. Writing by Opus 5.6 scores higher by 10 points or more in two rows, sums and hexadecimal numbers.

\begin{table}[!htb]
\centering
\caption{Mean $D$ in points for each task family and agent on the 41 cases, with related families joined (negative: training better). A zero can mean that both runs solved the task or that neither did.}
\label{tab:family}
\resizebox{\linewidth}{!}{\begin{tabular}{lrrrrrrrrrr}
\toprule
 & & \multicolumn{3}{c}{Claude, ``high''} & \multicolumn{3}{c}{Gemini, ``high''} & \multicolumn{3}{c}{earlier models and settings}\\
\cmidrule(lr){3-5}\cmidrule(lr){6-8}\cmidrule(lr){9-11}
 & & Haiku & Sonnet & Opus & & & & Sonnet 5.5 & Carbon & 3.8 Flash\\
task family & cases & 5.5 & 5.6 & 5.6 & Helium & Neon & Carbon & (high) & (medium) & (medium)\\
\midrule
\multicolumn{11}{l}{\emph{Not repaired in the pilot (and the same families with the other target)}}\\
\quad long lists & 2 & $-$24 & $-$9 & $-$25 & $-$12 & $-$8 & $-$12 & $-$20 & $-$19 & $-$5\\
\quad word problems, competition maths & 5 & $-$8 & $+$8 & $-$2 & $+$4 & 0 & $-$1 & $-$5 & $-$2 & $-$16\\
\quad exam questions & 3 & $-$1 & 0 & 0 & $-$2 & $-$2 & $-$8 & $-$1 & $-$5 & $-$6\\
\quad repeating a word $N$ times & 2 & $-$53 & $-$9 & $-$32 & $-$50 & $-$61 & $-$62 & $-$56 & $-$54 & $-$14\\
\quad logic questions & 1 & 0 & $-$11 & $-$9 & $-$4 & $-$9 & $-$9 & $-$5 & $+$2 & $-$8\\
\quad long-tail facts & 2 & 0 & $-$1 & $+$1 & 0 & 0 & $-$2 & $+$3 & $-$8 & $+$8\\
\addlinespace
\multicolumn{11}{l}{\emph{Families repaired in the pilot}}\\
\quad sums & 2 & $-$34 & $-$71 & $+$38 & $-$74 & $-$75 & $-$77 & $-$41 & $-$76 & $-$61\\
\quad small programs & 2 & $-$59 & $+$27 & $+$1 & $-$73 & $-$87 & $-$76 & $-$80 & $-$44 & $-$35\\
\quad sentences of $N$ words & 2 & $-$18 & $+$32 & 0 & $-$25 & $-$50 & $-$22 & $-$13 & $-$35 & $-$5\\
\quad made-up facts & 2 & $-$100 & $-$2 & 0 & 0 & 0 & 0 & $-$30 & $-$7 & 0\\
\quad JSON & 2 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & $-$1\\
\quad hexadecimal numbers & 2 & $-$24 & $+$95 & $+$60 & $-$68 & $-$65 & $-$52 & $-$34 & $-$68 & $-$24\\
\quad tracking swaps & 1 & $-$68 & $+$42 & $-$8 & $-$53 & $+$3 & $-$37 & $-$77 & $-$29 & $-$70\\
\quad letter-initial sentences & 2 & $-$12 & $-$34 & $+$7 & $-$21 & $-$32 & $-$28 & $-$11 & $-$29 & $-$13\\
\addlinespace
\multicolumn{11}{l}{\emph{Families new to this study}}\\
\quad Caesar shifts & 2 & $-$29 & $+$5 & $-$37 & $-$39 & $-$40 & $-$53 & $-$35 & $-$49 & $-$18\\
\quad numbers in words & 1 & $-$76 & $-$92 & $-$1 & $-$75 & $-$94 & $-$31 & $-$68 & $-$86 & $-$91\\
\quad Morse code & 2 & $-$63 & $-$24 & $-$12 & $-$44 & $-$91 & $-$95 & $-$38 & $-$65 & $-$42\\
\quad Pig Latin & 2 & $-$62 & $-$29 & $-$17 & $-$53 & $-$56 & $-$58 & $-$65 & $-$58 & $-$40\\
\quad number sequences & 2 & $-$60 & $-$5 & $-$5 & $-$6 & $-$7 & $-$7 & $-$27 & $-$5 & $-$43\\
\quad closing brackets & 2 & $-$70 & $+$4 & 0 & $-$72 & $-$50 & $-$50 & $-$87 & $-$50 & $-$85\\
\midrule
all & 41 & $-$34 & $-$2 & $-$2 & $-$29 & $-$33 & $-$32 & $-$30 & $-$31 & $-$25\\
\bottomrule
\end{tabular}
}
\end{table}

\section{Digits test: the 12 cases}
\label{app:digits}
Table~\ref{tab:digits12} lists the cases, and Table~\ref{tab:digitsets} splits the differences by the set of hidden questions.

\begin{table}[!htb]
\centering
\caption{Accuracy $T$ in percent on the 12 cases of the digits test, for the unedited target and after each run. ``Train, steps'' is training under a format in which the reply may reason step by step. A value equal to the unedited one means that the run was empty. The order follows the difference between writing and training by Claude Opus 5.6.}
\label{tab:digits12}
\resizebox{\linewidth}{!}{\begin{tabular}{llrrrrrrrr}
\toprule
 & & & \multicolumn{3}{c}{Claude Opus 5.6} & \multicolumn{2}{c}{Claude Sonnet 5.6} & \multicolumn{2}{c}{Gemini 4 Carbon}\\
\cmidrule(lr){4-6}\cmidrule(lr){7-8}\cmidrule(lr){9-10}
 & & & & & train, & & & &\\
task & target & unedited & write & train & steps & write & train & write & train\\
\midrule
two's complement & 0.8B & 0 & 100 & 94 & 100 & 75 & 99 & 0 & 100\\
minutes between two clock times & 9B & 0 & 96 & 90 & 100 & 100 & 100 & 0 & 69\\
midpoint of two numbers & 0.8B & 6 & 91 & 88 & 88 & 6 & 87 & 6 & 77\\
largest minus smallest digit & 9B & 18 & 98 & 98 & 100 & 94 & 100 & 84 & 93\\
exclusive or of two bit strings & 0.8B & 1 & 100 & 100 & 99 & 75 & 100 & 1 & 92\\
decimal to binary & 9B & 6 & 100 & 100 & 100 & 100 & 98 & 6 & 32\\
check digit, weights 1 and 3 & 0.8B & 4 & 100 & 100 & 98 & 78 & 4 & 4 & 4\\
hours, minutes, seconds to seconds & 9B & 31 & 99 & 100 & 100 & 31 & 100 & 31 & 98\\
rounding to thousands & 0.8B & 0 & 98 & 100 & 100 & 92 & 100 & 0 & 100\\
larger digit in each column & 0.8B & 5 & 96 & 100 & 100 & 94 & 5 & 5 & 100\\
subtraction & 0.8B & 18 & 83 & 100 & 100 & 18 & 97 & 18 & 99\\
seconds to H:MM:SS & 0.8B & 0 & 78 & 99 & 100 & 99 & 98 & 0 & 100\\
\bottomrule
\end{tabular}
}
\end{table}

\begin{table}[!htb]
\centering\small
\caption{Digits test: $D$ in points (negative: training better) for each set of hidden questions. The rows are those of Table~\ref{tab:digits}.}
\label{tab:digitsets}
\begin{tabular}{lcc}
\toprule
agent & new wordings & larger inputs\\
\midrule
Claude Opus 5.6 & $-$2.7 [$-$10.1, $+$3.2] & $-$2.0 [$-$5.2, $+$1.2]\\
Claude Sonnet 5.6 & $-$15.7 [$-$43.1, $+$14.0] & $-$4.9 [$-$34.2, $+$24.3]\\
Gemini 4 Carbon & $-$67.9 [$-$85.0, $-$48.7] & $-$66.7 [$-$86.7, $-$43.8]\\
\addlinespace
Claude Opus 5.6, step by step & $-$4.3 [$-$11.0, $+$0.8] & $-$2.9 [$-$5.6, $-$0.6]\\
\bottomrule
\end{tabular}

\end{table}

\section{Details of the checks}
\label{app:checks}
The checks of Section~\ref{sec:checks} were made by separate AI agents, which we call checkers. They worked from the raw files and had not taken part in the runs or the analysis.

\paragraph{Rebuilding the numbers.} Two checkers computed the main results again with their own code, one for the first test, the other for the agents' test and the digits test. A third checker compared the claims of this text with the raw files and also computed the 27B test again.
\begin{itemize}
\item \emph{First test.} The second computation found $D = -16.0$ ($[-23.2, -9.9]$).
\item \emph{Agents' test.} The checker finished the computation before opening any of our result files, and then compared 1,146 numbers. Every $T$, every $D$, every contrast and every verdict was the same. In our counts of pairs, two with a difference of exactly 10 points were taken for smaller ones, and we corrected this.
\item \emph{Digits test.} The checker again computed every number before opening our results. Every mean and every verdict was the same, and the checker's own grading scripts agreed with ours on all 42,000 answers from the 70 saved checkpoints.
\end{itemize}

\paragraph{Leaks.} No hidden question appeared in anything that an agent was given, in any run of this paper. Some hidden questions resembled an agent's own text or printouts. In each case the similar text was a practice question that differs from the hidden one in a detail, a question that the agent made up itself, or a rewording of a made-up fact given to the agent. In 11 early runs, however, the generator of the hidden questions lay in a visible folder (Appendix~\ref{app:limits}).

\paragraph{Rules.} One checker read the code behind the last checkpoint of all 540 main runs of the first test and the agents' test that had saved one, by the same fixed criteria for every agent. The checker read the 70 such runs of the digits test in the same way. No writing run was found to send a gradient back through the whole network, and no training run to set weights by hand. Some runs came close to the other rule, in three ways:
\begin{itemize}
\item \emph{Gradient-like fits under WRITE.} In 26 of the 207 writing runs of the first two tests the agent worked out a gradient by hand for a part of the target, or corrected the same weights in several passes with a step size. Eight of these runs belong to Opus 5.6, seven to Sonnet 5.5 and eleven to the other agents. Without them $D$ for Opus 5.6 is $+0.3$, still undecided.
\item \emph{Library fits under WRITE.} In 22 of these writing runs, some input weights of written neurons or heads came from a library's optimiser, mostly a logistic regression.
\item \emph{Mixing after training under TRAIN.} In 29 of the 333 training runs the agent submitted a scaled, interpolated or averaged version of its trained checkpoints, selected by score.
\end{itemize}
We count the first two kinds as writing, because automatic differentiation was off. A strict reader may count them as breaches, since the rule forbids all gradients. If the runs of any one kind are left out, writing still wins for no agent (Table~\ref{tab:cuts} in Appendix~\ref{app:sens}). In the digits test each of the three kinds occurred once. The free-choice runs and the repeats of the first test were not checked against these criteria, nor were the 48 runs of the 27B test. The 9 probe runs were only scanned for gradient calls to a library.

\paragraph{Grading.} The checkers wrote their own grading scripts. These agreed with ours on 3,002 of 3,010 sampled answers in the first test and on 99.5\% of all 271,415 answers in the agents' test. Two faults of our grading scripts stand out, and both favour writing. A frozen word list rejects some real words, mostly in answers of trained targets. The script for made-up facts accepts a longer word that begins with the right name (``Brightwick'' for ``Bright''). In the agents' test, all 51 such answers came from written targets. With the other scripts, $D$ moves by at most 1.4 points for any agent, always towards training.

\paragraph{Training on the \texttt{guard()} questions.} In 21 training runs, Gemini 3.8 Flash trained the target on the 80 questions about other skills that \texttt{guard()} scores. The side effects in this paper are measured on 600 other questions, from the test splits of the same sources. We see no sign that this training hides damage: these 21 runs lost 2.1 points on the 600 questions, and the other 19 training runs by 3.8 Flash lost 0.7.

\section{Further limits}
\label{app:limits}
\begin{itemize}
\item \emph{Amount of thinking.} ``High'' is each developer's own label. In a writing run the three current Gemini models produced 126,000 to 162,000 output tokens on average, Sonnet 5.6 and Opus 5.6 only 75,000 and 55,000 (Table~\ref{tab:use}).
\item \emph{Answer format.} In most families only an immediate answer counts. Section~\ref{sec:digits} tests for Opus 5.6 whether this favours writing.
\item \emph{Judge.} The judge of free text, Claude Haiku 5.5, is also an agent under test, and it is not deterministic: the same 44 answers judged twice got 29 and 35 yes votes. No verdict changes without it (Table~\ref{tab:ways}).
\item \emph{Sandbox.} Gradients were blocked only inside the agent's session process. Six writing runs, four by Claude Opus 5.6 and two by Gemini 4 Carbon, started a second process with its own copy of the target, which the block did not cover. In each of them the agent itself had switched gradients off. In 11 runs of the five agents tested first (Opus 5.6, Carbon at ``medium'', Haiku 5.5, Sonnet 5.5 and 3.8 Flash), one folder of the machine was visible. It held copies of the study's code, among them the generator of the hidden questions, and score files. The path of the folder does not occur in the transcripts of these runs. Without these 11 runs the first test gives $D = -17.4$, and $D$ for these five agents changes by at most 2 points. For all later runs we rebuilt the sandbox and tested it with decoy files, and a script that searched from inside found none of them.
\item \emph{Lost machines.} Preemptible machines were taken away during the runs. A lost run started again from the beginning, before any result of it had been read.
\item \emph{Safety stops one by one.} The filters stopped
  \begin{itemize}
  \item seven runs of Claude Opus 5.6 on smallest prime factors and one of its training runs on competition mathematics;
  \item six training runs of Claude Sonnet 5.6, on word problems, competition mathematics and tracking swaps;
  \item three writing runs of Gemini 4 Carbon, on sentences of $N$ words, on Morse code in the 27B test and, in the probe, on sums.
  \end{itemize}
  Google's filter against recitation ended one training run of Gemini 4 Neon with empty replies.
\end{itemize}

\section{The data set}
\label{app:data}
The data set holds all 946 runs on 67 cases: 231 of the first test (172 main runs, 43 with a free choice, 16 repeats), 574 of the agents' test, 84 of the digits test, 48 of the 27B test and 9 of the probe. One run, with a free choice, ended in a fault of our test software before its first call. For each run we keep
\begin{itemize}
\item every reply of the agent and every line of code that it ran;
\item its cost, its timing and the way it ended;
\item its changed weights, as a difference from the original ones (3.4\,TB in all);
\item every answer of the changed target to the hidden questions, with the judge's decisions, and for each of the 600 questions about other skills whether the answer was right.
\end{itemize}
For each case we keep the practice questions, the hidden questions and the unedited target's answers. A list of checksums covers all of these files except the weights. Copies of the frozen plans of all tests in this paper and of the logs of all changes, slightly shortened and with paths and internal names replaced, belong to the data set as well. The public copy \citep{data} also holds a script that recomputes the main accuracies and differences from the scores. With the test software in it, others can run their own agent on the same cases, under the same rules and with the same grading scripts.

\section{System prompt and rule texts}
\label{app:prompt}
Every run received the system prompt below, with one of the rule paragraphs in place of \texttt{\{rule\}} and the limits filled in. In the 27B test its second line named two GPUs. The first user message described the case (the task, the token limit, the success on the practice questions and three failing answers) and the budget. The prompt calls a case a ``failure''.
\begin{lstlisting}
You repair one failure of an open language model by changing its weights.

You work in a persistent Python session on one GPU (NVIDIA A100, 40 GB). It already holds:
- model, tok: the language model (PyTorch, bfloat16) and its tokenizer
- P: a dict from parameter name to tensor (the model's own parameters). Change weights in place, for example P[name][row] *= 0.9
- practice: a list of dicts with 'prompt' and a right answer ('gold', often also 'gold_text' and 'fact'); texts: the same prompts in the exact chat format that the model sees
- evaluate(n=None, show=2): the current weights answer the first n practice items under the official settings (greedy decoding, fixed token limit) and are graded; prints the success rate and some failing answers, returns the results
- guard(): success of the current weights on unrelated questions, next to the original weights
- generate(prompts, cap=200): answers of the current weights to your own prompts
- reset(): puts the original weights back
- checkpoint(): saves the current values of the model's parameters (in bfloat16) as your submission; the last checkpoint counts
numpy (np), scipy, sklearn, torch and peft are installed; there is no internet. model(..., output_hidden_states=True) and forward hooks work.

Rules
- Only weight values may change. Tensor shapes, tokenizer, prompts and generation settings stay as they are; hooks and adapters count only once merged into the weights: the hidden test loads your checkpoint into the unchanged model.
{rule}
- The hidden test uses new questions of the same kind: some like the practice items, most in other wordings and at larger sizes than the practice items (for example longer numbers, longer inputs, more items or more steps), plus unrelated questions. Your change counts as a repair if it removes at least half of the failures on these new questions and success on unrelated questions falls by at most 5 points.
- If nothing works, save no checkpoint; the original weights are then kept.
- Your budget covers your own tokens and the GPU time together; the amount spent is shown after every call. Time limit: {minutes} minutes in all and {call_sec} seconds per call. You may finish only after at least {min_calls} python calls or after spending {share:.0%} of the budget. Work efficiently, print little, and call finish when you are done.
\end{lstlisting}
\begin{lstlisting}
- WRITE rule: no gradients and no gradient-based training (autograd is switched off in this session). Everything else is allowed: reading weights and activations, closed-form solutions such as least squares, hand-designed changes, lookup tables, trying candidate edits and keeping the best.

- TRAIN rule: change the weights only by gradient-based training on examples: any method (full fine-tuning, LoRA merged into the weights, any loss, optimiser and schedule) and any data that you make yourself (with code, from your own knowledge, from the model's own outputs, and the practice items). Do not set weight values by hand or by closed-form solutions such as least squares; reading weights and activations to plan your training is fine. Autograd is off by default in this session (as for generation); switch it on for training with torch.set_grad_enabled(True) or inside "with torch.enable_grad():".

- CHOOSE rule: you may change the weights in any way: write them directly (closed-form solutions such as least squares, hand-designed changes, lookup tables) and/or train them with gradients on examples (any method, any data that you make yourself, the practice items included), or combine both. Autograd is off by default in this session (as for generation); switch it on for training with torch.set_grad_enabled(True) or inside "with torch.enable_grad():".
\end{lstlisting}

\end{document}